%% file: main.tex
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{tikz}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Exact realization of nonflat Boolean parity costs on Sun trees},
 pdfauthor={Robert Barritz},pdfsubject={Preprint; conditional candidate results}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\DeclareMathOperator{\dist}{dist}

\newcommand{\xor}{\mathbin{\oplus}}
\title{Exact realization of nonflat Boolean parity costs on Sun trees\\
\large Intrinsic recognition and exact construction at treewidth two}
\author{Robert Barritz\\ \small Prepared with substantive AI assistance}
\date{Preprint, edition 10, 24 October 2026\\
\small DOI: \href{https://doi.org/10.5281/zenodo.23620355}{10.5281/zenodo.23620355}}
\begin{document}
\maketitle
\begin{abstract}
A nonnegative Boolean cost table has a strict parity gap when every value
on one parity class is smaller than every value on the other. We characterize
its exact realization by nonnegative unary and pair costs, minimized over
hidden Boolean variables, at ordinary treewidth two and the minimum pair-scope
budget. Conditional on the published equality-graph and ternary synthesis
results, the criterion applies to every number of observed variables.
On a supplied Sun tree, canonical recovery and gluing are sufficient exactly
when the preferred global mean covers the sum of the minimum block budgets.
A positive reallocation attains those budgets without an allocation linear
program. We then remove the need to prescribe a tree. Intrinsic matrix tests
characterize admissible edge cuts, and four preferred boundary values give
the capacity cost of each vertex tripartition. A subset dynamic program
selects a realizing tree without enumerating complete labelled trees.
For an explicit table of $N=2^n$ entries, recognition uses
$O(N^2+N3^{n-1})$ exact arithmetic operations and $O(N)$ stored arithmetic
words, with polynomial bit length. A passing table yields an exact network
with $4n-9$ hidden variables and $9(n-2)$ genuine pair scopes; a failing table
has an independently checkable all-tree rejection certificate. Input grid
$D^{-1}\mathbb Z$ is preserved by every primitive cell, with cells in
$[0,\max F]$. A parity equation on the block tree makes a bounded rounding
of the positive allocation integral after scaling; integer-valued targets
therefore admit integer-valued primitive costs.
The algorithm is polynomial in explicit input size, not in $n$.
Finite real-cell presentations give the same existence answer for rational
targets.
\end{abstract}
\noindent\textbf{Status and human assessment.}
These are proof-supported candidate results conditional on the two published
candidate premises stated below. The scalar allocation, intrinsic recognition
and input-grid mathematical arguments have received scoped AI reviews.
Written proofs and exact software checks are supplied; they do not confer
established status under AIM-R. No human mathematician has examined this work. The
author's project reading is non-specialist reading. No proof-assistant
formalization is claimed. Edition-specific coverage and the prospective
exposition assessment are recorded in the accompanying assurance record.
\tableofcontents
\input{introduction}
\input{paper_core}
\input{intrinsic_recognition}
\input{assurance}
\begingroup\small
\bibliographystyle{plain}
\bibliography{references}
\endgroup
\end{document}

%% file: introduction.tex
\section{The inverse realization problem}\label{sec:introduction}

A hidden-variable representation is useful only if it retains the costs one
intends to represent. For a Boolean cost table, retaining its minimizers is
weaker than retaining every table entry. Here we require equality at every
boundary assignment, including its absolute baseline. We also require every
primitive cost to be nonnegative. These two requirements turn the placement
of costs inside a graph into a genuine constraint.

Our starting point is a structural result about representations of ordinary
treewidth two. In the strict parity regime, the least possible number of
pair scopes is attained only by trees of six-vertex graphs called Suns
\cite[Theorem~1.1]{parity}. The structural theorem identifies the possible
graphs. It does not say which prescribed nonuniform tables each graph can
realize. This paper answers that inverse question, conditional on that
structural theorem and the local ternary synthesis theorem
\cite[Theorem~12.13]{compression}.

The main difficulty is how to distribute costs among the blocks. A unary
transfer across a shared hidden variable preserves the energy of every
complete assignment. Nevertheless canonical recovery can produce negative
local odd entries. Clamping them to zero can destroy all the branches that
attain one boundary value. The eight-variable example in
Section~\ref{sec:cover-counterexample} shows this failure for a selected
allocation. The positive reallocation theorem resolves the existence question:
a simple invariant budget decides whether a different allocation succeeds.
Its mechanism is that the global parity gap bounds every invariant connector
field, allowing all blocks to attain their minimum budgets simultaneously.
The affine coordinates used to find that allocation may introduce fractions.
A final parity correction on the block tree removes them: bounded rounding
preserves the capacity inequalities and puts the complete local tables back
on the original input grid. Thus an integer-valued target needs no
fractional primitive costs.

There is a second difficulty: the tree itself is usually unknown. The
flat-preferred case already has an all-tree subset recurrence and full-input
certificates \cite[Theorem~7.1, Section~7]{parity}. Here we extend that
method to nonflat preferred tables. Listing all labelled trivalent trees
introduces $(2n-5)!!$ complete candidates.
We avoid that enumeration by testing possible edge cuts directly from $F$.
Passing the tests on every edge is equivalent to the canonical gluing test
on the whole tree. The block budget is then determined by the three leaf
sets incident to that block, independently of their internal refinements.
This permits dynamic programming over subsets. Its negative output is a
checkable lower bound across every tree, rather than failure on one selected
topology. Section~\ref{ir:section} explains the reduction and its proof.

\subsection{Conventions and graphs}
Write $\pi(x)=x_1\xor\cdots\xor x_n$ for parity, and let
$E_n=\{x:\pi(x)=0\}$ and $O_n=\{x:\pi(x)=1\}$. We consider rational tables
$F:\{0,1\}^n\to\mathbb Q_{\ge0}$ with
\begin{equation}\label{eq:gap}
 \Delta:=\min_{x\in O_n}F(x)-\max_{x\in E_n}F(x)>0.
\end{equation}
If the odd class is preferred instead, complement one boundary coordinate.
This permutes table entries and never subtracts a constant. Set $M=\max F$.
The word \emph{nonflat} allows arbitrary variation within both parity classes;
the theorems also include the flat special cases.

A presentation has boundary bits $x$, hidden bits $z$, a nonnegative constant
$C$, nonnegative unary costs $U_i$ and nonnegative Boolean pair tables $Q_{ij}$,
and has response
\begin{equation}\label{eq:response}
 F(x)=\min_z\left(C+\sum_i U_i(y_i)+\sum_{\{i,j\}}Q_{ij}(y_i,y_j)\right),
 \qquad y=(x,z).
\end{equation}
All cells and all networks are finite. Primitive cells are rational unless
the finite-real extension is explicitly invoked. Pair costs on the same unordered pair
are aggregated. A pair is \emph{genuine} when its aggregate has nonzero mixed
difference $Q_{00}+Q_{11}-Q_{01}-Q_{10}$. A separable nonnegative table can be
split into a nonnegative constant and nonnegative unaries, so it is not
counted as a pair scope. Constants and unaries are uncharged but retained.
Treewidth refers to this genuine interaction graph, with bags of at most
three vertices; the boundary vertices are not completed to a clique.

A \emph{Sun} has ports $a,b,c$, private hidden vertices $u,v,w$, and edges
\[
 au,av,bv,bw,cw,cu,uv,vw,uw.
\]
A \emph{Sun tree} identifies ports of distinct Suns according to a tree,
one identification per tree edge. No port is used twice. Shared ports are
hidden connectors; the unshared ports are the labelled observed variables.
For $n$ observed ports there are $m=n-2$ blocks and $k=n-3$ connectors.
Equivalently, attach the observed ports as leaves of the block tree to obtain
an unrooted tree with $n$ labelled leaves and every internal vertex of degree
three. We call that tree $\mathcal T$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.05, every node/.style={font=\small},
 port/.style={circle,draw,fill=white,inner sep=2pt},
 hidden/.style={circle,draw,fill=black!18,inner sep=2pt}]
\node[port] (a) at (0,1.4) {$a$};
\node[port] (b) at (-1.4,-.9) {$b$};
\node[port] (c) at (1.4,-.9) {$c$};
\node[hidden] (u) at (.6,.2) {$u$};
\node[hidden] (v) at (-.6,.2) {$v$};
\node[hidden] (w) at (0,-.7) {$w$};
\foreach \i/\j in {a/u,a/v,b/v,b/w,c/w,c/u,u/v,v/w,u/w}
 \draw (\i)--(\j);
\node at (0,-1.5) {one literal Sun};
\begin{scope}[xshift=6.2cm,scale=.85]
\node[hidden] (U) at (-.9,0) {$U$};
\node[hidden] (V) at (.9,0) {$V$};
\node[hidden] (L1) at (-2.2,1) {$L_1$};
\node[hidden] (L2) at (-2.2,-1) {$L_2$};
\node[hidden] (L3) at (2.2,1) {$L_3$};
\node[hidden] (L4) at (2.2,-1) {$L_4$};
\draw (U)--node[above] {$\rho$}(V);
\draw (U)--node[above] {$q_1$}(L1);
\draw (U)--node[below] {$q_2$}(L2);
\draw (V)--node[above] {$q_3$}(L3);
\draw (V)--node[below] {$q_4$}(L4);
\foreach \name/\x/\y in {L1/-2.2/1,L2/-2.2/-1,L3/2.2/1,L4/2.2/-1}{
 \draw (\name)-- +(0,.65);
 \draw (\name)-- +(.6,0);
}
\node at (0,-1.85) {six Sun blocks and eight observed leaves};
\end{scope}
\end{tikzpicture}
\caption{Left: the nine-edge interaction graph of one Sun. Right: a block-incidence
tree, not a factor graph; each shaded vertex represents an entire Sun and
each labelled link a shared port. The short terminal edges represent the
eight observed leaves. Both $U$ and $V$ have no directly observed port.}
\label{fig:trees}
\end{figure}

\subsection{The two imported results}\label{sec:premises}
We identify the imported mathematical interfaces explicitly. Their published
status is that of AI-assisted candidate theorems, and that status is not
promoted here. The fixed-tree recovery and exchange arguments below do not
use a graph census or any earlier finite nonflat classification.

\begin{proposition}[Imported structural premise P1]\label{prop:P1}
For rational nonnegative presentations satisfying \eqref{eq:gap}, ordinary
treewidth at most two requires at least $4n-9$ hidden variables and at least
$9(n-2)$ genuine pair scopes. Every presentation with exactly $9(n-2)$ scopes,
after hidden isolates are minimized into the retained constant, has genuine
graph a Sun tree with $m=n-2$ blocks and $k=n-3$ shared ports. This is a
statement about every scope optimum, without a secondary minimization of its
hidden count.
\end{proposition}
This is the part of \cite[Theorem~1.1, Sections~2--4]{parity} used here.
Our later rational approximation argument explains its application to a
finite real-cell source with rational response.

On a ternary face let $e,e'$ be its even rows and $o,o'$ its odd rows.
The face \emph{strictly prefers even parity} when
$\gamma=f(o)+f(o')-f(e)-f(e')>0$. This is a sum inequality, not an
entrywise separation of the two local parity classes.

\begin{proposition}[Imported ternary premise P2]\label{prop:P2}
Let $f$ be a nonnegative rational ternary table whose six faces strictly
prefer even parity. Write $e_1,e_2,e_3$ for the coordinate vectors.
It has a nonnegative width-two realization if and only if
\begin{equation}\label{eq:majority}
 f(s)\le\sum_{\dist(s,t)=1} f(t)\qquad(s\in\{0,1\}^3)
\end{equation}
and at least one even center $d$ passes the following scalar test. Put
\[
 p=f(d),\quad U_i=f(d\xor e_i),\quad
 \lambda_i=f(d\xor(111\xor e_i)),\quad t=f(d\xor111).
\]
The test is
\begin{equation}\label{eq:P2}
 \sum_{i=1}^3\max(0,U_i-p,t-\lambda_i)
 \le \sum_{i=1}^3\lambda_i-p.
\end{equation}
A passing center gives a literal Sun realization on any rational additive
grid containing $f$, with primitive cells in $[0,\max f]$.
Lowering odd entries while retaining nonnegativity and weak even-face
inequalities preserves feasibility at that selected center.
\end{proposition}
The capacity and constructor are \cite[Lemmas~12.8--12.10 and 12.12, and
Theorem~12.13]{compression}; the majority inequality is its Lemma~12.2.
For the grid conclusion, P2 fixes a feasible choice of local branches,
subtracts the resulting grid-valued lower bounds, and solves the remaining
flow problem integrally after scaling. The final pair tables use only
addition, subtraction, comparisons and minima.
The odd-lowering assertion follows from \cite[Lemma~12.12]{compression}
together with the even-row majority observation in
Section~\ref{sec:finite-recognition}.
The six strict face inequalities mean that on each face the two odd values
sum to more than the two even values. They do not require a strict global
separation of the local even and odd values.

\subsection{Main result}\label{sec:main}
\begin{theorem}[Exact recognition and constructor]\label{thm:main}
Assume P1 and P2. Let $n\ge3$ and let the rational nonnegative table $F$
satisfy \eqref{eq:gap}. The following are equivalent:
\begin{enumerate}
\item $F$ has a finite nonnegative width-two presentation with exactly
      $9(n-2)$ genuine pair scopes.
\item On at least one labelled tree $\mathcal T$, preferred recovery and
      canonical one-violation gluing pass, and
      \[
      A\ge\sum_v\ell_v,\qquad
      A=\operatorname{mean}_{x\in E_n}F(x),\qquad
      \ell_v=\tfrac12\bigl(j_{v,(2)}+j_{v,(3)}+j_{v,(4)}\bigr).
      \]
      Here $j_{v,(1)}\le\cdots\le j_{v,(4)}$ are the four odd residuals
      of the canonical ternary table at $v$, defined in
      \eqref{eq:odd-residual}.
\item The intrinsic recognition algorithm of Theorem~\ref{ir:recognition}
      accepts $F$ without a prescribed tree.
\end{enumerate}
A passing tree admits an explicit strictly positive allocation and an
explicit input-grid allocation with nonnegative raw entries; the latter may
have zero even entries. Neither needs an allocation LP or joint-attainer
branching.
The constructor produces $4n-9$ hidden variables, $9(n-2)$ genuine scopes
and $4(n-2)$ bags of size three. For every positive integer $D$ with
$F(x)\in D^{-1}\mathbb Z$, its primitive cells can all belong to
$D^{-1}\mathbb Z\cap[0,M]$.
Finite nonnegative real-cell presentations give the same existence answer
for rational $F$. With $N=2^n$ explicit entries, recognition uses
$O(N^2+N3^{n-1})$ exact arithmetic operations and $O(N)$ arithmetic words.
A negative answer has an independently checkable certificate excluding all
trees at the minimum scope budget.
\end{theorem}

The proof has two stages. P1, Theorem~\ref{thm:positive-reallocation} and
Section~\ref{sec:literal-construction} prove the equivalence of the first
two items and the supplied-tree construction. Section~\ref{ir:section}
then proves the equivalence with the third item using those already proved
results, rather than assuming the conclusion of this introductory theorem.

The residuals describe the difference between each odd value and the affine
extension of its four even values. Their invariance under unary transfer
is the reason the criterion has a single total budget. The input must pass
the canonical tests as well: the budget alone does not recognize arbitrary
tables on arbitrary trees. The subset recurrence avoids complete-tree
enumeration and is polynomial in the explicit table length and bit size;
it remains exponential in the number $n$ of observed variables. It does not
assume generic coefficients or a unique optimal tree. The grid conclusion
concerns the primitive costs, even though intermediate affine coordinates
and recurrence labels can still have quarter-grid denominators.

\begin{example}[A nonflat four-boundary table]\label{ex:four}
Let $x=(a,b,c,d)$ and set
\[
 F(x)=6+\tfrac14a+\tfrac12c+2\pi(x).
\]
The preferred costs vary from $6$ to $27/4$; the other costs vary from $8$
to $35/4$. Thus $\Delta=5/4$. On the two-block tree define
\[
 f_L(a,b,q)=3+\tfrac14a+2(a\xor b\xor q),\qquad
 f_R(q,c,d)=3+\tfrac12c+2(q\xor c\xor d).
\]
For even $x$, precisely one connector value makes both triples even, and
the other raises the cost by four. For odd $x$, each connector value makes
precisely one triple odd, and both give $F(x)$. The unperturbed local table
$3+2\pi$ passes P2: at $000$ it has $p=3$, all $U_i=t=5$, all
$\lambda_i=3$, and demand $6$ equals capacity $6$. Adding a nonnegative
observed unary to an incident edge table preserves its literal realization
and its mixed difference. Thus this example has an exact nonnegative
eighteen-scope representation. It illustrates a genuine tie between two
attaining blocks, rather than selecting a preferred block arbitrarily.
\end{example}

\input{related_work}

\subsection{How to read the proof}
First solve the parity equations on the incidence tree and recover the
preferred local costs. Maxima over boundary contexts then determine the
canonical odd values. An exchange removes unnecessary pairs of violations,
giving the canonical gluing test. We retain a separate criterion for checking
a chosen allocation, and explain its possible failure with an example.
The new step is then entirely analytic: odd residuals give a minimum constant
budget per block; parity averages bound the fields; and whole connector
ownership attains every budget with all entries positive. To preserve the
input grid, we next solve a parity equation on the block tree and round each
connector field in a compatible arithmetic progression. The strict gap
absorbs the rounding error. Literal synthesis completes the
supplied-tree part of Theorem~\ref{thm:main}. Finally, compatible-cut
inheritance replaces global gluing by intrinsic edge tests; path cancellation
gives an intrinsic vertex cost; and the subset recurrence proves complete
recognition, construction and rejection over all tree shapes.

%% file: related_work.tex
\subsection{Relation to earlier work}
Exact representation by hidden-variable minimization is the standard
quadratization problem. For parity itself, Boros, Crama and
Rodr\'iguez-Heck give unrestricted constructions and matching auxiliary
counts of \(\lceil\log_2 n\rceil-1\)
\cite[Theorems 5 and 11 in the author manuscript]{BorosCramaRodriguezHeck2020}.
Our resource restrictions are different: the graph has ordinary treewidth
two and each primitive cost table is nonnegative. The linear counts used
here are confined to that model.

Recognition by binary cost functions also has an established literature.
\v{Z}ivn\'y, Cohen and Jeavons characterize the four-variable submodular
functions expressible by binary submodular functions
\cite[Theorems 3.8 and 3.14]{ZivnyCohenJeavons2009}.
That restriction differs from the present combination of graph width,
nonnegative primitive cells and an exact scope count.

Cost transfers preserving the energy of every complete assignment are
standard reparametrizations \cite{CooperSchiex2004,DlaskWernerGivry2023}.
Integer-preserving transfers also occur in soft-consistency methods
\cite[Introduction]{DlaskWernerGivry2023}. Our input-grid assertion is
specific to nonnegative minimum-scope realizations at treewidth two; it is
not a new general principle of integer reparametrization.
Min-sum elimination and its dependence on graph width are also standard
\cite{Dechter1996,Dechter1999}; tropical graphical models already exhibit
minima of sums and polyhedral parameter regions
\cite[Theorem 2 and Section 5]{PachterSturmfels2004}.
Parity-character orthogonality is standard Boolean Fourier analysis
\cite[Section~1.3]{ODonnell2014}. Our contribution uses these familiar
tools for a particular inverse problem. The strict global parity gap bounds
the invariant local fields, making all minimum block budgets simultaneously
attainable with positive raw entries. This removes the transfer-feasibility
search. A further arithmetic step combines incidence parity on the block
tree with bounded rounding: the complete allocated tables, and hence their
primitive realizations, retain the input grid. The positive allocation
supplies the slack needed for that step. Neither energy-preserving
reparametrization nor character orthogonality is claimed as a new general
method.

Dynamic programming on allowed leaf subsets with a cost attached to each
vertex tripartition is an established tree-optimization pattern; the ASTRAL
recurrence is one explicit example \cite[Section~2]{MirarabEtAl2014}.
Within the present model, the flat-preferred case already has such a
recurrence and full-input optimality and rejection certificates
\cite[Theorem~7.1, Section~7]{parity}. We extend that recognition method to
nonflat preferred costs. The new steps prove that intrinsic edge tests are
equivalent to canonical gluing on a complete tree, retaining the
parity-dependent preferred values, and that its physical capacity is
determined by the four-point formula at each vertex tripartition.
These reductions make the existing optimization pattern applicable to the
nonflat inverse problem, including a checkable negative answer.

The equality-graph and ternary synthesis theorems are imported from the
companion papers, as stated in Section~\ref{sec:premises}. The exact
recognition bound concerns the explicit boundary table, not a succinct
description or oracle. We make no priority claim for the general methods
just described; the supporting literature screen records its scope and limits.

%% file: paper_core.tex
\section{Connector states are determined by parity}
\label{sec:connector-parity}

Fix a trivalent incidence tree $\mathcal T$. Its $n$ leaves are the
observed variables, and its $m=n-2$ internal vertices are the Sun blocks.
There are $k=n-3$ edges between blocks. Each such edge carries one shared
Boolean connector. The three variables incident to a block are its
\emph{ports}; a port is either an observed leaf or a connector. We fix an
order on the three ports of every block.

For a physical presentation, first assign the retained nonnegative constant
to any one block and each nonnegative unary to one incident block. Each
unary can be added to an incident pair table inside that block. Minimizing
its three private hidden bits at fixed ports gives a nonnegative ternary
response $G_v$. Conditional on the connectors, the private variables of
different blocks are disjoint. The global response is therefore the minimum
over connectors of $\sum_v G_v(r_v)$. This is the precise block decomposition
used in the necessity arguments below.

For a Boolean vector $z$, write $|z|_2$ for the sum of its coordinates
modulo two. An assignment of the observed variables $x$ and the connectors
$q$ induces a local row $r_v(x,q)\in\{0,1\}^3$ at every block $v$.
Call $v$ a \emph{violation} when $|r_v(x,q)|_2=1$. This terminology refers
only to parity, not to a failure of an inequality. Since every connector
occurs in two local rows,
\begin{equation}
 \bigoplus_v |r_v(x,q)|_2=|x|_2.
 \label{eq:parity-conservation}
\end{equation}
The point of introducing violations is that an exponentially large set of
connector assignments will reduce to assignments with at most one of them.

\begin{lemma}[The connector parity equations]
\label{lem:connector-equations}
Fix $x$ and a set $D$ of blocks. There is a connector assignment whose
violations are exactly $D$ if and only if $|D|\equiv |x|_2\pmod 2$.
When it exists, that assignment is unique.
\end{lemma}

\begin{proof}
Necessity is \eqref{eq:parity-conservation}. For an edge $e$ between blocks,
choose one of the two components obtained by cutting it. Let $B_e$ be its
observed leaves and let $V_e$ be its blocks. Sum the required local parity
equations over this component. The internal connectors cancel in pairs,
so the connector on $e$ is forced to be
\begin{equation}
 q_e=|x|_{B_e,2}\mathbin\oplus |D\cap V_e|_2,
 \label{eq:cut-parity}
\end{equation}
where $|x|_{B_e,2}$ is the parity of $x$ restricted to $B_e$.
These forced values satisfy the local equations: this follows by removing
a leaf block, or by taking the difference between the cut equation at a
block and the equations on its incident components. The final block equation
is precisely the assumed parity condition. Thus the forced values give
existence as well as uniqueness.
\end{proof}

For even $x$, denote the assignment with no violations by $q^0(x)$, and
write $r_v^0(x)=r_v(x,q^0(x))$. For odd $x$, denote the assignment whose only
violation is $v$ by $q^v(x)$, and write $r_w^v(x)=r_w(x,q^v(x))$.
In particular,
\begin{equation}
 q_e^0(x)=|x|_{B_e,2},\qquad
 q_e^v(x)=|x|_{B_e,2}\mathbin\oplus\mathbf 1_{\{v\in V_e\}}.
 \label{eq:preferred-single-connectors}
\end{equation}
The choice of a cut side in these formulas is immaterial: the formulas from
the opposite side agree because the prescribed number of violations has
the same parity as $x$.

We next explain why these parity assignments describe every physical
presentation, after complementing connector coordinates if necessary.

\begin{lemma}[Preferred connector uniqueness]
\label{lem:preferred-connector}
Suppose a nonnegative Sun-tree presentation has response $F$, with
\[
 \Delta=\min_{|x|_2=1}F(x)-\max_{|x|_2=0}F(x)>0.
\]
At every optimum for an even boundary row, each connector is uniquely
determined by the observed parity on either side of its cut. Its two
values for the two parities are different. Independent complementation of
the connector coordinates therefore makes all preferred connector states
equal to $q^0(x)$.
\end{lemma}

\begin{proof}
Cut one connector. Suppose even boundary rows $x$ and $y$ have opposite
observed parities on one side of the cut, but admit optima with the same
connector bit. Exchange their complete assignments on that side. This is
a valid exchange because the bit at the attachment agrees. Both resulting
boundary rows are odd. The sum of the two feasible energies is unchanged,
and hence is at most $2\max_{|z|_2=0}F(z)$. On the other hand, the sum of
the two responses is at least $2\min_{|z|_2=1}F(z)$, a contradiction.

Each cut-side parity occurs in an even boundary context: both cut
components contain observed leaves. The sets of connector bits used by
optima of the two parities are therefore nonempty, disjoint subsets of a
two-element set. Each is a singleton. Complementing this connector once,
if needed, makes its bit the cut-side parity. These coordinate changes are
independent on different connectors.
\end{proof}

The assertion concerns connectors. It does not assert uniqueness of the
three private hidden variables within a Sun. The complementations preserve
every cost: they permute arguments of the incident tables.

We will repeatedly use the fact that every branch of the incidence tree
contains an observed leaf. A component of $t$ blocks obtained by cutting
one block edge has $t+1$ observed leaves: of its $3t$ ports, $2(t-1)$ are
used by internal links and one by the cut. This count also shows that a
block at the end of any nontrivial path has an observed leaf in a branch
away from that path.

\section{Recovering the preferred local costs}
\label{sec:preferred-recovery}

After the connector normalization, every even boundary optimum has even
local rows. Thus a necessary first condition is the existence of four
preferred local values at each block such that
\begin{equation}
 F(x)=\sum_v f_v(r_v^0(x))\qquad (|x|_2=0).
 \label{eq:preferred-additivity}
\end{equation}
The values $f_v$ in this step may be signed. Requiring them to be
nonnegative too early would discard valid presentations: a unary cost of
a connector may be assigned to either of its two incident blocks.

Here is a direct recovery that uses no division. Remove a leaf block in
the current block tree. Call its two current boundary ports $a,b$, and
call its connector to the remaining tree $q$. The current boundary ports
may include connectors exposed by previous removals. Write the current
even boundary function as $H(a,b,y)$, where $y$ lists the outside ports.
Choose one outside port and let $y^{(q)}$ be zero except for that port,
whose value is $q$. For $q=a\oplus b$, set
\begin{align}
 L(a,b,q)&=H(a,b,y^{(q)})-H(0,q,y^{(q)}),
 \label{eq:cherry-local}\\
 H'(q,y)&=H(0,q,y).
 \label{eq:cherry-residual}
\end{align}
Both arguments of $H$ in \eqref{eq:cherry-local} have even parity.
When a decomposition exists, the outside contributions cancel in their
difference. What has been removed from the leaf contribution depends
only on $q$ and is absorbed into the remaining tree through
\eqref{eq:cherry-residual}. Continue until one three-port block remains.
Its preferred values are the four remaining entries. At every removal
before the last block there are at least two outside ports, so the chosen
reference is available.

For an arbitrary table, this computation only produces a proposed
decomposition. One then tests \eqref{eq:preferred-additivity} on every even
row. The test is necessary by the cancellation just described, and it is
sufficient for the existence of the preferred decomposition because the
displayed equality is exactly that decomposition. For $n=3$ there is no
removal step; the input's four even values are the preferred local bank.

\begin{lemma}[All freedom is connector unary transfer]
\label{lem:unary-freedom}
Any two solutions of \eqref{eq:preferred-additivity} differ by adding a
unary function to one end of each connector and subtracting it at the
other. The two values of each unary function are independent real
parameters. There is no further freedom.
\end{lemma}

\begin{proof}
Subtract the two decompositions and consider a leaf block with connector
$q$. At either fixed value of $q$, compare the two allowed local even
rows while holding the outside assignment fixed. The outside terms
cancel, so the difference of the local contributions is the same on
these two rows. It is therefore a unary function of $q$. Transfer that
function to the adjacent block and remove the leaf. Induction proves the
claim. Conversely, the two contributions of every such transfer cancel
on each connector assignment, so every choice gives another solution.
If all resulting local differences vanish, the leaf argument forces its
connector unary to vanish; removal proves the same at every edge. Thus
the $2k$ transfer values are independent.
\end{proof}

Fix an orientation on every connector $e$ and write its transfer as
$h_e:\{0,1\}\to\mathbb R$. At its initial block it is added, and at its
terminal block it is subtracted. Let
\begin{equation}
 H_v(r)=\sum_{e\text{ incident to }v}\varepsilon_{v,e}h_e(r_e),
 \qquad \varepsilon_{v,e}\in\{1,-1\}.
 \label{eq:transfer-sum}
\end{equation}
Here $r_e$ is the coordinate of the local row belonging to connector $e$.
For every full assignment, not just a preferred assignment,
\begin{equation}
 \sum_v H_v(r_v(x,q))=0.
 \label{eq:transfer-cancellation}
\end{equation}
The preferred response space consequently has dimension $4m-2k=2n-2$.
This dimension count explains the $2k$ parameters; it is not needed for
the recovery algorithm.

\section{The canonical odd entries}
\label{sec:canonical-extension}

The odd boundary values impose lower bounds on the odd local entries.
For an odd local row $a$ at block $v$, define
\begin{equation}
 f_v(a)=
 \max_{\substack{|x|_2=1\\r_v^v(x)=a}}
 \left(F(x)-\sum_{w\ne v}f_w(r_w^v(x))\right).
 \label{eq:canonical-odd}
\end{equation}
Every term on the right outside block $v$ is a previously recovered even
entry. Thus \eqref{eq:canonical-odd} defines the odd entries without a
recursive dependency. It is the least value that prevents the branch
with its single violation at $v$ from undercutting any of its boundary
contexts.

The three components incident to $v$ have nonempty, disjoint observed
leaf sets partitioning the boundary. Specifying $a$ imposes one parity
equation in each component. These three equations are independent, so
every odd local row has exactly $2^{n-3}$ contexts in
\eqref{eq:canonical-odd}. For $n=3$ there is one context. The recovery and
these maxima preserve any additive rational grid containing $F$.

Define the canonical single-violation energies by
\begin{equation}
 E_v(x)=\sum_w f_w(r_w^v(x))\qquad (|x|_2=1).
 \label{eq:branch-energy}
\end{equation}
By construction $E_v(x)\ge F(x)$. A second necessary condition, which we
will prove sufficient for the signed canonical gluing, is
\begin{equation}
 \min_v E_v(x)=F(x)\qquad (|x|_2=1).
 \label{eq:canonical-gluing}
\end{equation}
Denote the nonempty set of attaining blocks by
\begin{equation}
 \operatorname{Att}(x)=\{v:E_v(x)=F(x)\}.
 \label{eq:attaining-set}
\end{equation}

\begin{lemma}[Covariance of the canonical extension]
\label{lem:canonical-covariance}
If the even entries are changed from $f_v$ to $f_v+H_v$, then the odd
entries recovered by \eqref{eq:canonical-odd} change by the same $H_v$.
In particular, the energies $E_v(x)$ and sets $\operatorname{Att}(x)$
are unchanged by every connector transfer.
\end{lemma}

\begin{proof}
Fix the local odd row $a$. For every context in its maximum,
\eqref{eq:transfer-cancellation} gives
\[
 \sum_{w\ne v}H_w(r_w^v(x))=-H_v(a).
\]
Therefore
\[
 \max_{r_v^v(x)=a}
 \left(F(x)-\sum_{w\ne v}(f_w+H_w)(r_w^v(x))\right)
 =f_v(a)+H_v(a).
\]
This identity proves the first assertion. The second follows by summing
the transfers on a complete connector assignment.
\end{proof}

\begin{example}[Executing one recovery step]\label{ex:recovery}
Return to Example~\ref{ex:four}. Remove the left block, using $c=q,d=0$
as the reference outside completion. On preferred rows, $q=a\oplus b$, and
\eqref{eq:cherry-local} gives
\[
 f_L(a,b,q)=\left(6+\tfrac14a+\tfrac12q\right)
             -\left(6+\tfrac12q\right)=\tfrac14a.
\]
The remaining preferred bank is
$f_R(q,c,d)=F(0,q,c,d)=6+c/2$ when $q\oplus c\oplus d=0$.
For an odd local row on the left, every context in
\eqref{eq:canonical-odd} has residual
$(8+a/4+c/2)-(6+c/2)=2+a/4$.
For an odd local row on the right, the residual is
$(8+a/4+c/2)-a/4=8+c/2$. Thus the canonical tables on all local rows are
\[
 f_L=\tfrac14a+2\pi(a,b,q),\qquad
 f_R=6+\tfrac12c+2\pi(q,c,d).
\]
Adding the constant unary $3$ to the left block and subtracting it from the
right recovers the physical local tables of Example~\ref{ex:four}.
The subtraction and maxima recover convenient coordinates; they do not
by themselves assert that each recovered table is physically realizable.
\end{example}

The canonical local tables already have the strict face inequalities
required by P2, even if some of their entries are negative.
For a ternary table $f$, a coordinate $i$ and a fixed bit $b$, put
\[
 \gamma_{i,b}(f)=
 \sum_{\substack{r_i=b\\|r|_2=1}}f(r)
 -\sum_{\substack{r_i=b\\|r|_2=0}}f(r).
\]
The two sums each contain two terms.

\begin{lemma}[Strict faces]
\label{lem:canonical-faces}
If preferred additivity holds, every canonical local face satisfies
$\gamma_{i,b}(f_v)\ge 2\Delta$. The same holds after any connector
transfer. Increasing odd entries cannot weaken these inequalities.
\end{lemma}

\begin{proof}
Fix the port corresponding to $i$. In each of the other two incident
components choose an observed assignment of each possible parity. In
the fixed component choose one assignment with the required parity.
Combining these choices gives four global boundary rows. Their preferred
or single-violation connector assignments agree with the corresponding
four local rows at $v$. The two even combinations have canonical energy
equal to their boundary values by preferred additivity. The two odd
combinations have single-violation energy at least their boundary values
by \eqref{eq:canonical-odd}. In the alternating sum, contributions outside
$v$ cancel because each component assignment occurs once on each side.
It follows that
\[
 \gamma_{i,b}(f_v)
 \ge 2\min_{|x|_2=1}F(x)-2\max_{|x|_2=0}F(x)=2\Delta.
\]
A unary on any port cancels from a face's alternating sum. Finally,
every odd entry occurs with a positive sign.
\end{proof}

\section{Removing extra violations by exchange}
\label{sec:pair-removal}

The parity equations allow assignments with three, five, or more
violations on an odd boundary row. Checking only single-violation branches
would be incomplete unless these other assignments could be excluded.
The following exchange does so for every finite tree; its proof does not
enumerate tree shapes or assignments.

For this section an energy means the sum of the local table entries at
the assigned ports. The tables may be the signed canonical tables. The
same argument applies to the actual local responses of a physical
presentation: feasible energies dominate $F$, while preferred optima
equal it.

\begin{lemma}[Two-violation exchange]
\label{lem:two-violation}
Suppose preferred energies equal $F$ and every single-violation energy
dominates $F$. On an even boundary row $x$, any connector assignment with
exactly two violations has energy at least $F(x)+2\Delta$.
\end{lemma}

\begin{proof}
Let the two violations be $v,w$, and consider their connecting path.
Choose an observed leaf $a$ in a branch at $v$ away from the path and
an observed leaf $b$ in such a branch at $w$. These leaves exist by the
branch count above. Put $y=x\oplus e_a\oplus e_b$, where $e_a$ now
denotes the boundary vector changing only leaf $a$.

Compare the two-violation assignment at $x$ with the preferred assignment
at $y$. Formula \eqref{eq:cut-parity} shows that their connector values
agree along the $v$--$w$ path. Exchange the entire branch containing $a$,
including its attachment value, between these two assignments. At $v$
this exchanges one port value and reverses its local parity; all rows
inside the exchanged branch move intact. Every block's pair of local
rows is therefore preserved as a multiset. The two resulting assignments
have boundary rows $x\oplus e_a$ and $x\oplus e_b$, and each has exactly
one violation, at $w$ or at $v$ respectively. If $E_2(x)$ denotes the
original two-violation energy, preservation of the energy sum gives
\begin{align*}
 E_2(x)+F(y)
 &\ge F(x\oplus e_a)+F(x\oplus e_b)\\
 &\ge F(x)+F(y)+2\Delta.
\end{align*}
The last inequality uses two odd rows on the first line and two even
rows on the second. Subtract $F(y)$.
\end{proof}

\begin{lemma}[Closest-pair removal]
\label{lem:closest-pair}
In any assignment with at least two violations, one can reverse the
connectors along a path joining two violations, remove those two
violations, and lower the energy by at least $2\Delta$.
\end{lemma}

\begin{proof}
Choose two violations $v,w$ at minimum distance. The interior of their
path contains no violation. Retain every actual port value on the path,
including each connector leading away from it and each observed port
incident to it. Complete each off-path component with no violations.
Such a completion exists: it has an observed leaf, so its observed
parity can be chosen to match the retained attachment value, and
Lemma~\ref{lem:connector-equations} then supplies its connectors.
Here that lemma applies to any sub-Sun-tree, with its attachment
connector treated as an observed leaf.
The completed boundary row is even and the only violations are $v,w$.

Reversing all path connectors removes these two violations. In the
completed context it therefore produces the preferred assignment, so
Lemma~\ref{lem:two-violation} says that it decreases the energy by at
least $2\Delta$. The local rows on the path, before and after reversal,
are exactly the same as in the original assignment. No block outside
the path changes in either context. Hence the energy difference is
identical in the original assignment, proving the assertion.
\end{proof}

\begin{proposition}[Canonical gluing]
\label{prop:canonical-gluing}
The signed canonical local tables have response exactly $F$ if preferred
additivity and \eqref{eq:canonical-gluing} hold. In a physical presentation
with a strict global parity gap, every minimizing connector assignment
has no violations on an even row and exactly one on an odd row.
\end{proposition}

\begin{proof}
Repeated closest-pair removal leaves no violations on an even row and
one on an odd row. In the canonical case their least energies are $F$
by the two stated tests, and every removed pair had positive excess.
In the physical case every assignment energy is at least the response;
the exchanges prove that an optimum cannot contain a removable pair.
\end{proof}

This is the reason the canonical extension only needed single-violation
contexts. The reduction holds for an arbitrary number of blocks.

\begin{corollary}[Necessity of the two canonical tests]
\label{cor:canonical-necessity}
A physical Sun-tree realization of $F$ necessarily passes preferred
additivity and canonical gluing on its incidence tree.
\end{corollary}

\begin{proof}
Preferred connector uniqueness gives preferred additivity from the
actual local responses $G_v$. Put their even entries in the recovered
coordinates by Lemma~\ref{lem:unary-freedom}. Each actual odd entry
dominates the corresponding canonical maximum, because every
single-violation context is a feasible assignment. On any odd boundary
row, Proposition~\ref{prop:canonical-gluing} supplies an actual attaining
single-violation branch. Lowering its odd term to the canonical value
cannot increase that branch's energy, whereas the defining maximum
prevents its energy from falling below $F$. Its canonical energy is
therefore exactly $F$. Transfer cancellation gives the same conclusion
in the recovered coordinates.
\end{proof}

\section{Nonnegative allocation and the global attaining condition}
\label{sec:physical-allocation}

The signed canonical gluing is not yet a nonnegative network. Choose
connector transfers and set
\begin{equation}
 a_v(r)=f_v(r)+H_v(r).
 \label{eq:raw-table}
\end{equation}
Require its four even entries to be nonnegative. Define the proposed
physical local target by leaving those entries fixed and raising negative
odd entries to zero:
\begin{equation}
 P_v(r)=
 \begin{cases}
  a_v(r),&|r|_2=0,\\
  \max\{0,a_v(r)\},&|r|_2=1.
 \end{cases}
 \label{eq:clamped-table}
\end{equation}
These tables still have strict faces, by Lemma~\ref{lem:canonical-faces}.
This section concerns a chosen allocation; later we eliminate these
allocation variables from the existential criterion.
One must test that each $P_v$ passes the selected-center P2 criterion.
There is also a global condition. Raising a local entry may remove an
attaining branch, and raising entries in several blocks may remove all
branches that attained the same boundary row.

\begin{theorem}[The allocation criterion on a fixed tree]
\label{thm:allocation-criterion}
Suppose preferred additivity and canonical gluing hold on $\mathcal T$.
There is a nonnegative Sun-tree realization of $F$ on this tree if and
only if some connector transfers have all the following properties:
\begin{enumerate}
 \item every allocated even entry $a_v(r)$ is nonnegative;
 \item each clamped table $P_v$ passes P2 at some even center;
 \item for every odd boundary row $x$, at least one canonical attaining
 block survives the clamp:
 \begin{equation}
  \bigvee_{v\in\operatorname{Att}(x)}
  \left[a_v(r_v^v(x))\ge0\right].
  \label{eq:attainer-cover}
 \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For sufficiency, the raw tables $a_v$ have the same response as the
canonical tables, since transfers cancel on every assignment. They
therefore have response $F$ by Proposition~\ref{prop:canonical-gluing}.
Clamping only raises assignment energies. In a single-violation branch
at $v$, all other local rows are even, so its clamped energy is exactly
\begin{equation}
 E_v(x)+\max\{0,-a_v(r_v^v(x))\}.
 \label{eq:clamped-branch-energy}
\end{equation}
A nonattaining branch cannot attain after this increase. An attaining
branch still attains exactly when its raw odd entry is nonnegative.
Thus \eqref{eq:attainer-cover} preserves a branch of energy $F(x)$
on every odd row. On even rows the preferred branch is unchanged.
Replacing each $P_v$ by its literal P2 Sun now gives response $F$.

For necessity, let $G_v$ be the actual ternary response of each physical
Sun, after preferred connector normalization. Its preferred entries
give a solution of \eqref{eq:preferred-additivity}. By
Lemma~\ref{lem:unary-freedom}, they equal $f_v+H_v$ for some transfers.
For an odd local row, every single-violation context is feasible, so
\eqref{eq:canonical-odd} and Lemma~\ref{lem:canonical-covariance} imply
$G_v(r)\ge a_v(r)$. Since $G_v$ is nonnegative, $P_v(r)\le G_v(r)$
on odd rows, with equality on even rows.

Proposition~\ref{prop:canonical-gluing}, applied to the actual responses,
provides an attaining single-violation branch on each odd boundary row.
If it violates $v$, its canonical energy is at least $F(x)$ and no
larger than the actual energy $F(x)$. Equality follows, and the sole
possibly changed local term satisfies
$a_v(r_v^v(x))=G_v(r_v^v(x))\ge0$. Thus $v$ witnesses
\eqref{eq:attainer-cover}.

Finally choose a P2 center for $G_v$. The odd entries have only been
lowered to obtain $P_v$, and strict faces have been retained. The
selected-center odd-lowering statement in P2 therefore preserves that
center's capacity and neighbor conditions. Equivalently, this follows
directly from the inequalities in Section~\ref{sec:finite-recognition}: their odd left
sides and positive-part demands can only decrease. Hence each $P_v$
passes P2.
\end{proof}

\begin{lemma}[Blocks with observed ports need no clamp]
\label{lem:observed-positive}
If every allocated even entry is nonnegative and $v$ has an observed
port, then every odd entry of $a_v$ is at least $\Delta$.
\end{lemma}

\begin{proof}
Fix an odd local row $r$. Flip that observed port to obtain an even
neighbor $r'$. Complete all components outside $v$ in preferred parity,
keeping its connectors fixed. The two resulting boundary rows differ
only at this observed leaf, and the outside energies are identical.
Preferred additivity gives their even energy. The maximum in
\eqref{eq:canonical-odd}, in its transferred form, therefore gives
\[
 a_v(r)\ge a_v(r')+\Delta\ge\Delta.
\]
\end{proof}

Call an odd local row \emph{uniquely essential} if, for some boundary row,
its sole-violation branch is the only member of $\operatorname{Att}(x)$.
A separate essential-row test requires that raw entry to be nonnegative;
the joint condition permits any one member of a tie to survive.

Only blocks with three connector ports can genuinely require clamping.
For $n\le7$ there is at most one such block. Indeed, two degree-three
vertices in a tree of maximum degree three require at least four leaf
vertices, and hence at least six blocks, or $n\ge8$. When there is only
one unobserved block, an odd boundary row either has an observed-port
attainer, which is automatically safe, or has that unobserved block as
its unique attainer. In that range one can express the global condition
using just uniquely essential odd entries. At eight boundary variables,
the next example shows that these separate tests need not certify a
selected allocation. Section~\ref{sec:positive-reallocation} proves that a different allocation
can satisfy the joint condition whenever the local feasibility test passes.

\section{Why local feasibility does not certify an allocation}
\label{sec:cover-counterexample}

We give the first possible example with two unobserved blocks. One
allocation fails even though every clamped local table is feasible.
A second, explicit allocation on the same tree realizes the same target.
Thus the obstruction concerns the allocation, not the target or the tree.

Take six blocks. Four leaf blocks have ports $(a_i,b_i,q_i)$,
$1\le i\le4$, and the two internal blocks have ports
$(q_1,q_2,\rho)$ and $(q_3,q_4,\rho)$. Call the latter $U$ and $V$.
Write $s_i=a_i\oplus b_i$. Define the eight-boundary target by
\begin{equation}
 F=
 \begin{cases}
 36,&s_1\oplus s_2\oplus s_3\oplus s_4=0,\\
 37,&s_1\oplus s_2\oplus s_3\oplus s_4=1,
       \ s_1\oplus s_2=0,\\
 38,&s_1\oplus s_2\oplus s_3\oplus s_4=1,
       \ s_1\oplus s_2=1.
 \end{cases}
 \label{eq:eight-target}
\end{equation}
Its global parity gap is $1$.

Choose canonical even values zero on the four leaf blocks and $U$,
and $36$ on $V$. Each leaf block has canonical odd value $2$.
The canonical odd value at $U$ is $1$ when $q_1=q_2$, and $2$
otherwise. The canonical odd value at $V$ is $37$ when $q_3\ne q_4$,
and $38$ otherwise. These follow directly from
\eqref{eq:canonical-odd}: fixing the row at $U$ or $V$ fixes the low
or high sector of \eqref{eq:eight-target}; fixing a leaf block leaves
an outside choice reaching the high sector.

On a low odd row the canonical energies of the $U$ and $V$ branches
are both $37$, while each leaf branch has energy $38$. On a high
odd row all six branches have energy $38$. Thus no odd local entry
is the unique attainer for any global row. Every condition that
protects only uniquely essential entries is empty in this example.

Orient each $q_i$ transfer away from its leaf block, so the transfer
is added at the leaf and subtracted at its internal neighbor. Take
\[
 h_{q_1}=h_{q_2}=h_{q_3}=(8,0),\qquad h_{q_4}=(0,8),
 \qquad h_\rho=(26,10),
\]
where $h_\rho$ is added at $U$ and subtracted at $V$. The raw internal
tables, in row order $000,001,\ldots,111$, are
\begin{align*}
 a_U&=(10,-5,20,2,20,2,26,11),\\
 a_V&=(2,20,-5,10,11,26,2,20).
\end{align*}
The four leaf targets are
\begin{align*}
 P_{L_1}=P_{L_2}=P_{L_3}&=(8,2,10,0,10,0,8,2),\\
 P_{L_4}&=(0,10,2,8,2,8,0,10).
\end{align*}
After clamping, the two internal targets become
\begin{align*}
 P_U&=(10,0,20,2,20,2,26,11),\\
 P_V&=(2,20,0,10,11,26,2,20).
\end{align*}
All six local targets pass P2. For the first three leaves one may
use center $011$ or $101$, and for the fourth $000$ or $110$.
The internal tables pass at $000$: for $P_U$, the capacity is $20$
and the three demands are $(10,10,0)$; for $P_V$, the capacity is
$36$ and the demands are $(10,0,18)$. In coordinate order
$(i,b)=(1,0),(1,1),(2,0),(2,1),(3,0),(3,1)$, their six face
margins are respectively
\[
 (8,3,8,3,4,7),\qquad (8,3,3,8,7,4).
\]
Every odd neighbor deficit of these two tables is at most $-14$,
so their neighbor inequalities also hold.

Nevertheless take $s=(0,0,0,1)$. The required value is $37$.
The canonical $U$ branch uses its odd row $001$, and the canonical
$V$ branch uses its odd row $010$. Both raw entries are $-5$.
Clamping raises both attaining branch energies from $37$ to $42$.
A leaf branch still has energy $38$. All single-violation energies
still dominate $F$ and all preferred energies are unchanged, so
Lemma~\ref{lem:closest-pair} excludes any smaller energy from
an assignment with extra violations. The resulting response is
therefore $38$ rather than $37$.
Every other one of the sixteen $s$-patterns has a surviving target
branch. Since each pattern has $2^4$ boundary contexts, the one
defective pattern changes sixteen entries of the boundary table.

The condition \eqref{eq:attainer-cover} rejects precisely this
loss: neither member of $\operatorname{Att}(x)=\{U,V\}$ has a
nonnegative raw odd entry. The example separates the local question
``is each clamped table a physical Sun?'' from the global question
``does at least one attaining branch remain for each boundary row?''

\paragraph{A successful allocation on the same tree.}
Keep the canonical tables and the transfer directions, but take
$h_{q_i}=(6,6)$ for every $i$ and $h_\rho=(18,18)$. Every allocated
even entry is now $6$. The four leaf tables are all
$(6,8,8,6,8,6,6,8)$, and the two internal tables are
\[
 (6,7,8,6,8,6,6,7),\qquad (6,8,7,6,7,6,6,8).
\]
Every entry is nonnegative, so no clamping occurs and the connector
transfers cancel in every global assignment. The response is therefore
exactly $F$. At center $000$, each table has capacity $12$; its demand
vector is $(2,2,2)$, except at $U$, where it is $(2,2,1)$.
The majority inequalities hold since each entry is at most $8$ and
each sum of three neighbors is at least $18$. Thus P2 constructs all
six Suns. Gluing them gives $23$ hidden bits and $54$ genuine pair
scopes, with integer primitive cells. The supplied literal witness
is also checked directly at all $256$ boundary rows. This example
shows both outcomes on the same tree: the first allocation passes
every local test and loses a global attainer; the second preserves
all branches and realizes the target.

\section{An invariant minimum budget for each block}
\label{sec:finite-recognition}\label{sec:scalar-budget}

The preceding example asks whether a particular allocation survives
clamping. We now ask a different question: does \emph{some} successful
allocation exist? The answer will be one scalar inequality, after the two
canonical tests. No search over transfers or local centers is needed.

For a local row $r$, write
$\sigma(r)=((-1)^{r_1},(-1)^{r_2},(-1)^{r_3})$.
The four even rows have sign product $+1$. Their canonical values determine
a unique affine function
\begin{equation}\label{eq:affine-preferred}
 f_v(r)=\mu_v+\sum_{p=1}^3 c_{vp}\sigma_p(r)\qquad(r\in E_3).
\end{equation}
Explicitly, $\mu_v=\frac14\sum_{r\in E_3}f_v(r)$ and
$c_{vp}=\frac14\sum_{r\in E_3}\sigma_p(r)f_v(r)$.
For an odd row define its \emph{odd residual}
\begin{equation}\label{eq:odd-residual}
 j_v(r)=f_v(r)-\mu_v-\sum_p c_{vp}\sigma_p(r),\qquad r\in O_3.
\end{equation}
An added unary is affine in its one sign. It changes $\mu_v$ and the
corresponding $c_{vp}$, but not any $j_v(r)$. These four numbers therefore
measure the part of the odd costs that a connector transfer cannot move.

For two distinct odd rows $r,t$, $j_v(r)+j_v(t)$ is exactly the alternating
margin on their common face: the affine terms cancel. By
Lemma~\ref{lem:canonical-faces}, every such sum is at least $2\Delta$.
One residual may be negative, but every pair has positive sum.

Sort the four residuals as $j_{v,(1)}\le\cdots\le j_{v,(4)}$ and put
\begin{equation}\label{eq:local-budget}
 \ell_v=\frac{j_{v,(2)}+j_{v,(3)}+j_{v,(4)}}2,
 \qquad A=\frac1{2^{n-1}}\sum_{x\in E_n}F(x).
\end{equation}
The meaning of $\ell_v$ is the least possible affine constant allowed by
the block's capacity inequalities, regardless of its connector fields.

\begin{lemma}[Capacity lower bound]\label{lem:capacity-budget}
Suppose a connector allocation has nonnegative even entries, and its
odd-clamped table at block $v$ passes P2. If its affine constant is
$\alpha_v$, then $\alpha_v\ge\ell_v$.
Consequently local feasibility on every block requires
\begin{equation}\label{eq:scalar-budget}
 A\ge\sum_v\ell_v.
\end{equation}
\end{lemma}
\begin{proof}
Write the allocated affine fields as $\beta_{vp}$. At an even center $d$,
put $s=\sigma(d)$, $t=d\xor111$ and $r_p=d\xor e_p$. Define
\[
 k_{vp}(d)=\tfrac12\max\{j_v(t),j_v(r_p)\}>0.
\]
The two raw differences in the $p$th P2 demand are
$j_v(r_p)-2s_p\beta_{vp}$ and $j_v(t)-2s_p\beta_{vp}$; its capacity is
$2\alpha_v-2\sum_p s_p\beta_{vp}$. Thus the capacity inequality is
\begin{equation}\label{eq:spin-capacity}
 \alpha_v\ge\sum_{p=1}^3\max\{s_p\beta_{vp},k_{vp}(d)\}.
\end{equation}
This calculation remains valid if negative odd entries were clamped.
Indeed, for nonnegative even entries $p,\lambda_i$,
\[
 \max\{0,\max(0,U_i)-p,\max(0,t)-\lambda_i\}
   =\max\{0,U_i-p,t-\lambda_i\}.
\]
The additional terms $-p,-\lambda_i$ cannot exceed zero.

For each possible opposite row $t$, $2\sum_p k_{vp}(d)$ is the sum of
the three maxima of $j_v(t)$ with the other residuals. Its minimum is the
sum of the three largest residuals: choose $t$ with a smallest residual.
Choosing a larger one cannot lower this sum. Equation~\eqref{eq:spin-capacity}
therefore implies $\alpha_v\ge\ell_v$.

Connector constant transfers cancel. The preferred decomposition gives
$\sum_v\alpha_v=\sum_v\mu_v=A$, so summation proves
\eqref{eq:scalar-budget}.
\end{proof}

For reference, the odd-row neighbor inequality in these coordinates is
$2\alpha_v\ge j_v(r)$. At an even row its neighbor slack is
$2\alpha_v$ plus the sum of its three adjacent odd residuals.
These identities will verify the remaining P2 conditions in the construction.
More generally, lowering odd values preserves their own neighbor
inequalities and decreases the positive-part capacity demands. If weak
even-face inequalities and nonnegativity remain, the even-row neighbor
inequalities follow from a face through that row: its two odd entries sum
to at least that even entry and one other nonnegative even entry. This
justifies the odd-lowering use in Theorem~\ref{thm:allocation-criterion}.

\section{Parity averages give a positive reallocation}
\label{sec:positive-reallocation}

The local lower bounds could conceivably compete for the same connector
resources. The strict global gap prevents that competition. We first bound
the invariant fields, then give an allocation attaining all local budgets.

At an observed port let $b_i=c_{vp}$; it cannot be altered by a transfer.
At a connector $e=vw$ let
$B_e=c_{ve}+c_{we}$, the sum of its two endpoint coefficients. This sum
also cannot change. Set
\[
 M_E=\max_{x\in E_n}F(x),\qquad R=M_E-A\ge0.
\]
Here $M_E$ is the preferred maximum, whereas $M=\max_xF(x)$ still denotes
the maximum of the entire target.

\begin{lemma}[Bounds from parity averages]\label{lem:field-bounds}
The invariant coefficients satisfy $|b_i|\le R$ and $|B_e|\le R$.
For a block $v$ and port $p$ put $\bar c_{vp}=b_i$ if that port is observed,
and $\bar c_{vp}=B_e$ if it is a connector. Then every odd local row satisfies
\begin{equation}\label{eq:residual-field-bound}
 j_v(r)\ge R+\Delta-\bar c_v\cdot\sigma(r).
\end{equation}
\end{lemma}
\begin{proof}
On the preferred boundary class, a connector's sign is the product of the
observed signs on either side of its cut. Therefore
\begin{equation}\label{eq:preferred-characters}
 F(x)=A+\sum_i b_i(-1)^{x_i}+\sum_e B_e\chi_e(x),\qquad x\in E_n,
\end{equation}
where $\chi_e$ is that cut product. The nonconstant products in this
display are distinct on $E_n$. Each internal cut has at least two leaves
on either side, so it is neither a singleton nor its complement.
Two different tree edges give distinct cuts up to complement. To see the
latter fact, remove both edges. The two end components contain leaves,
and so does the middle component: some third branch leaves the path
between the removed edges and ends at an observed leaf.

Every proper nonempty sign product has mean zero on $E_n$. Distinct
products remain mean zero after conditioning one listed product to be
$+1$ or $-1$. This is the elementary orthogonality of parity characters
\cite[Section~1.3]{ODonnell2014}, applied modulo the product of all signs.
One can verify the cancellation directly: in a group of leaves whose total
product is fixed, flip one sign inside a proper nonempty subset and one
outside it. This preserves the total and reverses the subset product.
Conditioning a cut partitions the leaves into two such groups, and any
different listed character has a proper nonempty part in at least one.
The conditional means in \eqref{eq:preferred-characters} are consequently
$A+b_i,A-b_i$ or $A+B_e,A-B_e$. None exceeds $M_E$, proving the bounds.

Now fix $v$ and an odd row $r$ there. Removing $v$ leaves its three
incident observed components. Prescribe each component's total sign to
equal the corresponding port sign, and average uniformly over all observed
assignments with those products. A directly observed port is fixed. The
components are independent and all have observed leaves.

Use the connector assignment with sole violation at $v$. For a nonincident
edge, choose its cut side away from $v$. That side contains no violation,
so its connector sign is exactly its observed sign product, with no minus
sign. It is a proper nonempty product within one incident component and
averages to zero. Observed singleton terms outside $v$ cancel in the same
way. The incident fields are fixed. Thus the averaged sole-violation energy is
\[
 A+\bar c_v\cdot\sigma(r)+j_v(r).
\]
Every boundary row in this average is odd. Its sole-violation energy is
at least $F(x)\ge M_E+\Delta$. Rearranging gives
\eqref{eq:residual-field-bound}.

For $n=3$ there is one block and the last average is a single assignment.
For $n=4$ an external two-leaf component has fixed total product but each
individual sign still has mean zero. Thus neither small case is excluded.
\end{proof}

\begin{theorem}[Positive reallocation]\label{thm:positive-reallocation}
Fix a tree passing preferred recovery and canonical gluing. The following
conditions are equivalent:
\begin{enumerate}
\item some allocation has nonnegative preferred entries and all its
odd-clamped local tables pass P2;
\item some allocation has all eight raw entries strictly positive at every
block, and all its local tables pass P2;
\item a nonnegative Sun-tree realization exists on this tree;
\item $A\ge\sum_v\ell_v$.
\end{enumerate}
For a passing budget one may give every connector's whole coefficient to
either endpoint, give zero to its other endpoint, set every block's constant
to $\ell_v$, and place the surplus $A-\sum_v\ell_v$ at any one block.
More generally any rational convex split of each connector coefficient works.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:allocation-criterion} gives $3\Rightarrow1$, and
Lemma~\ref{lem:capacity-budget} gives $1\Rightarrow4$. We prove
$4\Rightarrow2$ explicitly; then $2\Rightarrow3$ follows from energy
preservation and P2, and $2\Rightarrow1$ is immediate.

Choose for each connector a rational share $0\le\lambda_e\le1$. At its
two endpoints assign fields $\lambda_e B_e$ and $(1-\lambda_e)B_e$.
Leave observed fields equal to $b_i$. Denote all these new fields by
$\beta_{vp}$. Set $\alpha_v=\ell_v$ and add the nonnegative surplus at
one block. The sum of constants, each observed coefficient, and each
connector's coefficient sum are unchanged. Lemma~\ref{lem:unary-freedom}
therefore realizes these data by connector unaries. Let $T_v$ be the
resulting raw tables, with the original odd residuals $j_v$.

\emph{Capacity.} Fix any even center with sign vector $s$.
Its opposite odd row and its $p$th odd neighbor agree at port $p$, with
sign $-s_p$, and have opposite signs at the other ports. Averaging their
two bounds \eqref{eq:residual-field-bound} shows that
\[
 k_{vp}(d)\ge\frac{R+\Delta+s_p\bar c_{vp}}2.
\]
At a connector port with share $\lambda$, subtraction of $s_p\beta_{vp}$
leaves at least
\[
 \frac{R+\Delta+(1-2\lambda)s_pB_e}{2}\ge\frac\Delta2.
\]
At an observed port the same inequality uses $\lambda=1$ and $b_i$ in
place of $B_e$. Hence every maximum in \eqref{eq:spin-capacity} takes
its $k$ branch, at every center. Choose a center opposite a smallest
residual; then $\sum_p k_{vp}(d)=\ell_v\le\alpha_v$. Ties are harmless.

\emph{Positivity.} Write $u_v=2\beta_v-\bar c_v$. At an observed port
$u_{vp}=b_i$, and at a connector port it is $(2\lambda-1)B_e$.
Thus every $|u_{vp}|\le R$. For an even sign row $\tau$, its three odd
neighbors have sign-vector sum $\tau$. Summing their bounds and using
the three-largest definition of $\ell_v$ gives
\[
 T_v(\tau)\ge\tfrac32(R+\Delta)+\tfrac12u_v\cdot\tau
             \ge\tfrac32\Delta>0.
\]
For an odd sign row $\sigma$, the other three odd rows sum to $-\sigma$.
Use their three bounds for $\ell_v$, then the bound for $j_v(\sigma)$:
\[
 T_v(\sigma)\ge\tfrac52(R+\Delta)+\tfrac12u_v\cdot\sigma
                \ge R+\tfrac52\Delta>0.
\]
The surplus can only increase these values.

The odd neighbor inequalities hold because
$2\alpha_v\ge2\ell_v\ge\max j_v$: the other two members of the top
three residuals have positive sum. At an even row the neighbor slack is
$2\alpha_v$ plus its three adjacent odd residuals. Their sum is half
the sum of their three pair sums, so it is positive. Strict face margins
are unchanged by unaries. Thus all P2 conditions hold, proving item~2.

Every complete assignment has the same energy before and after the
connector transfers, including assignments with several violations.
Canonical gluing therefore still gives response $F$. There is no clamp
and no loss of an attaining branch. Applying P2 block by block proves item~3.
\end{proof}

The theorem proves existential redundancy of both the separate essential-row
tests and the joint condition \eqref{eq:attainer-cover}, after the canonical
tests. It does not assert that every locally feasible selected allocation
works: Section~\ref{sec:cover-counterexample} remains a counterexample to
that pointwise assertion. The remedy is a different, explicitly given allocation.

\paragraph{Computing the transfers.}
The construction can return the actual unaries, not merely the new tables.
Root the block tree and put $\delta_v=\alpha_v-\mu_v$.
For an edge from parent $u$ to child $v$, add $h_e$ at $u$ and subtract
it at $v$, where
\begin{equation}\label{eq:explicit-transfer}
 h_e(q)=-\sum_{w\text{ in the subtree at }v}\delta_w
               +(c_{ve}-\beta_{ve})(-1)^q.
\end{equation}
The slope changes the child's field to $\beta_{ve}$ and the parent's to
the complementary share. Subtree sums give the desired constant change
at every nonroot vertex; $\sum_v\delta_v=0$ gives it at the root.
For whole ownership by the parent, $\beta_{ve}=0$. This is a postorder
computation, not a linear-programming step.

\begin{example}[Reading the budget]\label{ex:scalar-budget}
For the flat four-boundary target with even value $6$ and odd value $8$,
both blocks have four residuals equal to $2$, so each $\ell_v=3$.
The mean is $A=6$: the budget holds at equality. Both new local tables
have even entries $3$ and odd entries $5$.

For a nonzero connector field, take two blocks with ports $(a,b,q)$ and
$(q,c,d)$, and prescribe even boundary values $7+(-1)^{a+b}$ and odd
values $9$. The preferred values are $6$ and $8$, so $A=7$ and
$\Delta=1$. Canonical preferred values may be $0$ on the left and
$7+\sigma_q$ on the right, where $\sigma_q=(-1)^q$. Both blocks have
odd residual $2-\sigma_q$: two values $1$ and two values $3$.
Thus both budgets are $7/2$, their sum is $A$, and the connector's total
coefficient is $B_e=1$.
Give that whole coefficient to the left block and zero to the right:
\begin{align*}
 T_L(a,b,q)&=\tfrac72+\sigma_q+(2-\sigma_q)\pi(a,b,q),\\
 T_R(q,c,d)&=\tfrac72+(2-\sigma_q)\pi(q,c,d).
\end{align*}
The odd left entries are $11/2$ and the odd right entries are
$11/2-\sigma_q$; all entries are positive. At centers $011$ on the left
and $101$ on the right, the P2 capacities are $9$ and $7$, with demand
vectors $(3,3,3)$ and $(1,3,3)$ respectively. Each holds at equality.
For odd boundary parity, both connector choices have energy $9$. For even
parity, the all-even choice has energy $7+(-1)^{a+b}$ and the other choice
costs four more. This shows concretely how whole ownership retains the
observable function while redistributing its local fields and constants.

For the eight-boundary target \eqref{eq:eight-target}, the four leaf
blocks have residuals $(2,2,2,2)$ and budgets $3$ each. Each internal
block has two residuals $1$ and two residuals $2$, giving budget $5/2$.
The total requirement is $17$, while $A=36$. All connector fields are zero.
One may give the leaves constants $3$, give $U$ constant $5/2$, and give
$V$ constant $5/2+19$. This is another successful allocation.
More generally, replacing the preferred baseline $36$ by $B$ and the
odd values by $B+1,B+2$ gives an exact threshold $B\ge17$ on this tree.

Negative residuals also occur in feasible tables. Take all odd values
equal to $13/4$ and the following even values, in row order $000,011,101,110$:
\[
 (3/4,11/4,11/4,11/4).
\]
The residuals, in odd-row order $001,010,100,111$, are
\[
 (3/2,3/2,3/2,-1/2).
\]
Here $A=\ell=9/4$ and center
$000$, opposite the smallest residual, passes. No residual-positivity
assumption is needed.
\end{example}

\section{Preserving the input grid}
\label{sec:arithmetic}

The positive allocation has more slack than local synthesis needs. We use
that slack to remove the fractions introduced by its affine coordinates.
The important constraint is not that each coordinate be integral: it is
that the \emph{complete table entries} be integral. A parity equation on
the block tree makes those requirements compatible across connectors.

\begin{proposition}[Input-grid preservation]\label{prop:uniform-grid}
Suppose the canonical tests and scalar budget pass on a supplied tree,
and $F$ takes values in $D^{-1}\mathbb Z$ for a positive integer $D$.
There is an exact realization on this same tree whose primitive cells lie
in $D^{-1}\mathbb Z\cap[0,M]$, independently of $n$ and the tree shape.
The construction retains $4n-9$ hidden variables and $9(n-2)$ genuine
pair scopes. The chosen $D$ need not be the least input denominator.
\end{proposition}
\begin{proof}
Scale all costs by $D$. Preferred recovery and canonical odd completion use
subtraction and finite maxima, so their tables $f_v$ are integral. The
strict global gap now satisfies $\Delta\ge1$. We construct integral local
tables, apply P2 on that grid, and finally divide by $D$.

\emph{The half-integer shifts.}
Let $E_v=\sum_{r\in E_3}f_v(r)$, so $\mu_v=E_v/4$.
For an odd row $r$, the affine extension of the even bank is
\[
 \mu_v+c_v\cdot\sigma(r)=E_v/2-f_v(r\xor111).
\]
Consequently
\begin{equation}\label{eq:grid-residual}
 j_v(r)=N_v(r)-E_v/2,\qquad
 N_v(r)=f_v(r)+f_v(r\xor111)\in\mathbb Z.
\end{equation}
Since $\ell_v$ is half the sum of three residuals,
\[
 \ell_v-\mu_v
 =\tfrac12\bigl(\text{sum of three integers}\bigr)-E_v
 \in\tfrac12\mathbb Z.
\]
Set $\alpha_v=\ell_v$ and put the full scalar surplus at a root block,
as in Theorem~\ref{thm:positive-reallocation}. The surplus is also a
half-integer because it is $\sum_v(\mu_v-\ell_v)$. Therefore
\begin{equation}\label{eq:grid-shift}
 t_v:=2(\alpha_v-\mu_v)\in\mathbb Z,
 \qquad \sum_v t_v=0.
\end{equation}

\emph{A parity equation on the tree.}
Choose a bit $z_e$ on each connector edge so that
\begin{equation}\label{eq:grid-parity}
 \sum_{e\ni v}z_e\equiv t_v\pmod2\qquad\text{at every block }v.
\end{equation}
There is a unique solution. For a parent--child edge, set $z_e$ equal to
the sum of $t_v$ over the child subtree, modulo two. At a nonroot block,
its parent-subtree sum minus its child-subtree sums is $t_v$. Modulo two,
subtraction and addition agree. The root equation follows from
$\sum_vt_v=0$. This is a single postorder pass.

\emph{Compatible rounding.}
Start with a whole-owner field allocation $\beta^0$ from
Theorem~\ref{thm:positive-reallocation}, keeping the constants $\alpha_v$
fixed. Orient each connector $e=vw$ so that
$\beta^0_{ve}=B_e$ and $\beta^0_{we}=0$. Choose $\beta_{ve}$ nearest
to $B_e$ in the unit-spaced progression
\begin{equation}\label{eq:grid-coset}
 c_{ve}+z_e/2+\mathbb Z,
\end{equation}
breaking a tie downward, and set $\beta_{we}=B_e-\beta_{ve}$.
Each endpoint field moves by at most $1/2$, and their sum stays $B_e$.
Moreover, since $B_e=c_{ve}+c_{we}$, both endpoint increments
$\beta_{ve}-c_{ve}$ and $\beta_{we}-c_{we}$ belong to
$z_e/2+\mathbb Z$. Observed fields stay equal to their canonical values.
The rounded fields need not be convex shares of $B_e$.

Define the new local table by
\begin{equation}\label{eq:grid-local-table}
 T_v(r)=\alpha_v+\beta_v\cdot\sigma(r)
             +j_v(r)\mathbf1_{\{r\in O_3\}}.
\end{equation}
Its difference from the integral canonical entry is
\[
 T_v(r)-f_v(r)=\alpha_v-\mu_v+
       \sum_{e\ni v}(\beta_{ve}-c_{ve})\sigma_e(r).
\]
A sign change does not change a half-integer modulo integers. Twice the
right side consequently has parity $t_v+\sum_{e\ni v}z_e=0$ by
\eqref{eq:grid-parity}. Thus every $T_v(r)$ is integral. All constants
still sum to $A$, observed fields are unchanged, connector field sums are
unchanged, and odd residuals are unchanged. Lemma~\ref{lem:unary-freedom}
therefore supplies connector unaries realizing this allocation. Formula
\eqref{eq:explicit-transfer} computes them. The sum of the local ternary
response costs is preserved for every assignment of all boundary and
connector variables, including assignments with several violated blocks.
Hence the boundary response remains $F$.

\emph{Why the rounding stays feasible.}
Let $q_v\le3$ count the connector ports at $v$.
The positivity estimates in Theorem~\ref{thm:positive-reallocation} and
the field displacement bound give
\begin{align*}
 T_v(r)&\ge(3\Delta-q_v)/2\ge0&& (r\in E_3),\\
 T_v(r)&\ge R+(5\Delta-q_v)/2\ge R+1&& (r\in O_3).
\end{align*}
An even entry can be zero when $q_v=3$ and $\Delta=1$; P2 permits this.
It is not necessary to retain strict positivity of every local entry.

At every even center $d$, the capacity proof of
Theorem~\ref{thm:positive-reallocation} gave
$k_{vp}(d)-\sigma_p(d)\beta^0_{vp}\ge\Delta/2$.
Rounding reduces that slack by at most $1/2$ on a connector and leaves
it unchanged on an observed port. Since $\Delta\ge1$, every maximum
in \eqref{eq:spin-capacity} still takes its $k$ branch, possibly in a
tie. Choose $d$ opposite a smallest residual; then
$\sum_pk_{vp}(d)=\ell_v\le\alpha_v$ proves capacity.
Strict faces are invariant under the affine transfers. Both neighbor
slacks identified after Lemma~\ref{lem:capacity-budget} depend only on
$\alpha_v$ and $j_v$, so they also remain valid. Every P2 hypothesis
holds for the new nonnegative integral table.

\emph{Cells, resources and the one-block case.}
Every preferred local row extends to an all-even boundary assignment.
Every canonical odd local row has a boundary context attaining the maximum
in \eqref{eq:canonical-odd}; its sole-violation energy is the corresponding
$F(x)$. These equalities survive the transfers. All new local entries
are nonnegative, so the selected entry is at most $F(x)\le M$.
Applying P2 therefore gives integral primitive cells in $[0,M]$.
The gluing and resource argument of
Section~\ref{sec:literal-construction} gives the stated hidden and genuine
scope counts and ordinary treewidth two. Dividing by $D$ proves the claim.

For $n=3$ there is one block and no connector: $A=\mu_v$, and the surplus
sets $\alpha_v=\mu_v$. The empty parity and rounding steps leave the
original integral table unchanged. The proof thus includes this case,
any positive input denominator $D$, and, by the initial complementation,
either preferred parity class.
\end{proof}

\paragraph{Example: fractions in coordinates, integers in costs.}
Return to the nonflat four-boundary table in
Example~\ref{ex:scalar-budget}, with even values $7+(-1)^{a+b}$ and odd
values $9$. The two constants are $7/2$, the connector coefficient is
$B_e=1$, and the parity equation gives $z_e=1$. The two canonical connector
coefficients are $0$ and $1$. Rounding to the progression
$1/2+\mathbb Z$ splits the field into $1/2$ at each endpoint.
The new local tables are
\[
 T_L=\tfrac72+\tfrac12\sigma_q+(2-\sigma_q)\pi(a,b,q),\qquad
 T_R=\tfrac72+\tfrac12\sigma_q+(2-\sigma_q)\pi(q,c,d).
\]
Their even entries are $3$ and $4$; their odd entries are $5$ and $6$.
Thus the half-integer coordinates cancel in every complete table entry,
and P2 produces integer primitive costs. The earlier whole-owner witness
was fractional, but that did not obstruct an integral realization.

For the degree-three endpoint, the six-boundary flat target $F=6$ on even
rows and $F=7$ on odd rows admits a four-block star with rounded central
table, in binary row order,
\[
 (0,2,2,2,2,2,2,4).
\]
Writing its connector signs as $\sigma_{q_1},\sigma_{q_2},\sigma_{q_3}$,
this table is $3/2-(\sigma_{q_1}+\sigma_{q_2}+\sigma_{q_3})/2+\pi$.
Each incident leaf table is $3/2+\sigma_{q_i}/2+\pi$, where $\pi$
is the parity of that block's three ports. The connector terms cancel on
summation, giving total energy six plus the number of odd blocks. The tree
parity equations permit zero odd blocks on even boundary rows and one on
odd boundary rows, proving the claimed response directly.
The zero even entry attains the rounding bound exactly; all local strict
faces and capacity tests still pass. This explains why the input-grid
constructor uses nonnegative, rather than strictly positive, local tables.

\begin{proposition}[Recognition on a supplied tree]\label{prop:scalar-algorithm}
For rational $F$ satisfying the strict gap, the following is an exact
finite procedure on a supplied labelled tree:
\begin{enumerate}
\item recover its preferred local values and test preferred additivity;
\item compute its canonical odd maxima and test the single-violation
      gluing condition;
\item form the four residuals at each block and test
      $A\ge\sum_v\ell_v$;
\item if it passes, use the minimum block constants and the surplus,
      correct the connector parities and round as in
      Proposition~\ref{prop:uniform-grid}, then synthesize the literal Suns.
\end{enumerate}
No allocation LP, local-center enumeration or joint-attainer branching is
needed. A failure at any of the first three steps excludes that supplied
tree, not every other topology.
\end{proposition}
\begin{proof}
The first two steps are necessary by Corollary~\ref{cor:canonical-necessity}.
When they pass, Theorem~\ref{thm:positive-reallocation} makes the third
step necessary and sufficient. Proposition~\ref{prop:uniform-grid}
supplies the fourth without changing that decision. A center opposite
a smallest residual is computed directly. All maxima and tests are finite
and use exact rational arithmetic.
\end{proof}

This proposition is the exact construction interface used after a tree
has been selected. Section~\ref{ir:section} supplies a complete intrinsic
recognizer over all trees by subset dynamic programming. It also provides
all-tree rejection certificates without storing one exclusion per complete
topology. Every strict-gap table need not attain the minimum scope budget.

The original supplied-tree negative records remain useful for diagnosing
a chosen topology: their checker recomputes a failed canonical test or
positive scalar deficit. They do not by themselves reject other topologies.
The all-tree certificate and its separate verifier are described in
Section~\ref{ir:certificates}. A stopped computation proves no rejection.

\section{Finite real presentations give the same rational answer}
\label{sec:real-cells}

The target table in this paper is rational. The recognition answer
does not change if a competitor is allowed finite nonnegative
real cells. Two points deserve care: the equality-graph premise
is stated in a rational model, and an arbitrary real allocation
need not itself be the rational allocation used for output.

First aggregate tables on each pair scope. A nonnegative separable
pair table can be removed from the genuine graph while retaining
nonnegative unaries and a nonnegative constant. Indeed, if its
minimum is at $(a_*,b_*)$ and it is separable, then
\[
 T(a,b)=c+\alpha(a)+\beta(b),\quad
 c=T(a_*,b_*),\quad
 \alpha(a)=T(a,b_*)-c,\quad
 \beta(b)=T(a_*,b)-c.
\]
All three terms are nonnegative. Minimize isolated hidden vertices
into the retained constant.

In a finite real presentation, approximate the remaining genuine
pair aggregates, unaries and constant by nonnegative rational
values. Choose the errors small enough to preserve each nonzero
pair mixed difference and to bound the error of every assignment
energy by some $\varepsilon<\Delta/3$. A minimum changes by no
more than the largest assignment-energy error. Thus the new
response still has a strict global parity gap. Its genuine graph,
scope count and width are unchanged. Premise P1 applies to the
rational approximation and classifies this graph; since it is the
same graph, it classifies the original real presentation as well.
This approximation is used only to establish structure. It does
not assert equality of the approximating response and $F$.

The necessity arguments above now give a real transfer allocation
on that Sun tree. Each actual local Sun has the closed P2
conditions at some center. To see this without extending a
rational premise silently, approximate that finite Sun's cells
by nonnegative rationals. Its responses converge and eventually
retain strict faces. One of the four P2 centers occurs along a
subsequence. Nonnegativity, the neighbor inequalities and the
positive-part capacity condition are closed and continuous, so
they hold at that center in the limit. Odd lowering to the
clamped canonical table preserves them as in the necessity proof
of Theorem~\ref{thm:allocation-criterion}.

The limiting local capacity inequalities give
$\alpha_v\ge\ell_v$ exactly as in Lemma~\ref{lem:capacity-budget}; their
sum is the rational preferred mean $A$. The rational canonical data thus
pass the scalar criterion. Theorem~\ref{thm:positive-reallocation} and
Proposition~\ref{prop:uniform-grid} construct a rational realization of
the original $F$ on the same tree. No approximation of the target is used
for this final construction. This proves equality of the finite-real and
rational existence answers. It makes no claim about irrational targets,
infinite cells or infinite networks.

\section{Constructing and checking the literal network}
\label{sec:literal-construction}

Apply the P2 constructor to each nonnegative input-grid local target $T_v$
from Proposition~\ref{prop:uniform-grid}, choosing
an even center opposite a smallest residual. Give each Sun three private hidden vertices and
identify its three ports with the prescribed leaves and shared
connectors. Primitive cells are nonnegative and at most the
largest local target entry, hence at most $M$ by
Proposition~\ref{prop:uniform-grid}. The gluing has
\[
 3m+k=4n-9\quad\hbox{hidden variables},\qquad
 9m=9(n-2)\quad\hbox{allowed pair scopes}.
\]
At fixed connector values the private hidden variables of
different blocks minimize independently. Their minimized local
costs are precisely $T_v$, so
the transfer invariance in Proposition~\ref{prop:uniform-grid} proves
exact equality of all $2^n$ absolute boundary values.

For completeness, the width-two decomposition is explicit. In a
Sun with ports $a,b,c$ and private hidden vertices $u,v,w$, use
the four bags
\[
 \{u,v,w\},\quad\{a,u,v\},\quad
 \{b,v,w\},\quad\{c,u,w\},
\]
joining the last three to the first. For each shared connector,
join the two port bags containing it. The block incidence graph
is a tree, so these joins give a bag tree with $4m$ bags. Each
private hidden vertex satisfies running intersection inside its
own four-bag tree; each connector occurs in its two joined port
bags; and each observed vertex occurs in one port bag. All bags
have size three.

There cannot be a nongenuine pair among the $9m$ allowed scopes.
If an aggregate on one pair were separable, the nonnegative
decomposition above would remove it from the genuine graph,
retaining the response and width with fewer than $9(n-2)$
genuine scopes. This contradicts P1's strict parity resource
lower bound. Hence all allowed scopes are genuine. If the odd
bank was originally preferred, undo the initial complement of a
boundary variable by permuting that argument in its incident
tables; this preserves every absolute cost and every resource
count.

The construction provides a witness that can be checked without
trusting its canonical recovery or scalar-budget calculations. A separate
checker may read only the literal pair tables, vertex names and
bag tree. It can verify nonnegativity, the edge sets, genuine
mixed differences and running intersection directly. It can
then minimize the $64$ assignments at each Sun and combine the
resulting three-port tables by two-state messages along the
incidence tree. Alternatively, generic variable elimination on
the literal pair factors computes the same boundary table.
These checks verify a normalized witness, not a certificate of
every possible negative search decision. The mathematical
necessity and sufficiency are established by the preceding
arguments, conditional on P1 and P2.

%% file: intrinsic_recognition.tex
\section{Recognition without a prescribed tree}
\label{ir:section}

The supplied-tree criterion leaves a combinatorial question: which tree
should be supplied? Listing complete trees is unnecessary. We first test a
possible edge directly from the boundary values. We then compute the cost
of a possible vertex from the three sets of leaves incident to it. These
two quantities allow a recurrence over subsets of the observed variables.
The recurrence considers every tree implicitly, while retaining only one
cost and one minimizing choice per subset.

Here and below a cut is a bipartition $S\mid S^c$ of the observed leaf set
$U=\{1,\ldots,n\}$ into nonempty parts. For an assignment $u$ on a set of
coordinates, $\pi(u)$ denotes its parity. Set $N=2^n$, so that $N$ is the
number of entries in the explicit input table. The following statement
includes equality at the capacity boundary and all ties between trees.

\begin{theorem}[Recognition, construction and rejection]
\label{ir:recognition}
Assume P1 and P2, and let the nonnegative rational table $F$ satisfy
\eqref{eq:gap}. The tests and recurrence below decide whether $F$ has a
width-two presentation with $9(n-2)$ genuine pair scopes, without listing
complete labelled trees. Recognition uses
\[
 O\bigl(N^2+N3^{n-1}\bigr)
 \quad\hbox{exact arithmetic operations and}\quad O(N)
 \quad\hbox{stored arithmetic words}.
\]
It is polynomial in the length and bit size of the explicit input table,
not polynomial in $n$.

A positive answer gives an attaining tree and, by
Propositions~\ref{prop:scalar-algorithm} and~\ref{prop:uniform-grid} and
Section~\ref{sec:literal-construction}, a literal network with
$4n-9$ hidden bits, $9(n-2)$ genuine scopes, and
primitive cells in $D^{-1}\mathbb Z\cap[0,M]$ when the input belongs to
$D^{-1}\mathbb Z$. A negative answer has an independently checkable table
of $O(N)$ integer labels, proving that no tree attains this scope budget.
The exact construction and independent witness evaluation are also
polynomial in explicit input size; the displayed sharper operation bound
concerns recognition.
\end{theorem}

The global interpretation of a rejection uses P1: it identifies all
minimum-scope equality graphs as Sun trees. Without P1 the same rejection
excludes all Sun trees, rather than independently excluding every width-two
graph. No new established status is asserted for either imported premise
or for the recognition theorem. Edition-specific review coverage is recorded
in Section~\ref{sec:assurance}.

\subsection{An intrinsic test for one edge}
\label{ir:cut-test}

Write a boundary assignment as $(u,v)$ on $S,S^c$. The preferred rows have
$\pi(u)=\pi(v)$. The first test asks for additive separation on these rows:
\begin{equation}
 F(u,v)=a(u)+b(v)\qquad\bigl(\pi(u)=\pi(v)\bigr).
 \label{ir:preferred-cut}
\end{equation}
This is an ordinary additive-matrix test in each of the two common-parity
sectors. Subtracting a reference row and column either supplies $a,b$ or
exhibits a failed rectangular identity. Each sector has one free constant:
for $i\in\{0,1\}$, $a$ on parity $i$ may increase by $c_i$, while $b$ on
that parity decreases by $c_i$.

For the opposite-parity rows, subtract this preferred bank and put
\begin{align}
 H(u,v)&=F(u,v)-a(u)-b(v),\notag\\
 R(u)&=\max_{\pi(v)\ne\pi(u)}H(u,v),\qquad
 C(v)=\max_{\pi(u)\ne\pi(v)}H(u,v).
 \label{ir:cut-maxima}
\end{align}
The second test is
\begin{equation}
 H(u,v)=\min\{R(u),C(v)\}
 \qquad\bigl(\pi(u)\ne\pi(v)\bigr).
 \label{ir:odd-cut}
\end{equation}
We call the cut \emph{admissible} when both tests pass. Changing $c_0,c_1$
shifts an entire opposite-parity sector by a constant, so the second test
does not depend on the chosen additive bank. A singleton-side cut always
passes: each of its parity index sets has one element. Ties in maxima need
no special convention.

The second test has a simple interpretation. Its residual matrix is the
minimum of a contribution from the left and a contribution from the right.
For any finite real matrix,
\begin{equation}
 H(u,v)=\min\{r(u),c(v)\}
 \quad\Longleftrightarrow\quad
 H(u,v)=\min\{\max_{v'}H(u,v'),\max_{u'}H(u',v)\}.
 \label{ir:min-matrix}
\end{equation}
To verify the forward direction, put $r_* =\max r$ and $c_* =\max c$.
The two maxima on the right are $\min(r(u),c_*)$ and
$\min(r_*,c(v))$; their minimum is $H(u,v)$. The reverse direction is
immediate. This also proves that a failure of \eqref{ir:odd-cut} has an
elementary witness: an entry smaller than both another entry in its row
and another in its column.

\begin{lemma}[Compatible cuts give canonical gluing]
\label{ir:compatible-cuts}
Fix a trivalent leaf-labelled tree. Preferred recovery and canonical
one-violation gluing pass on that tree if and only if all its internal
edge cuts are admissible. This equivalence is algebraic and holds for
finite signed real boundary values, without a strict-gap assumption.
\end{lemma}

\begin{proof}
We first split one admissible cut. Expose a connector $q$ and define
\begin{align}
 L(u,q)&=\max_{\pi(v)=q}\bigl(F(u,v)-b(v)\bigr),\notag\\
 K(v,q)&=\max_{\pi(u)=q}\bigl(F(u,v)-a(u)\bigr).
 \label{ir:project-components}
\end{align}
The preferred values of $L$ and $K$ are $a$ and $b$; their odd values are
$a+R$ and $b+C$. Hence preferred values add to $F$. On an odd row,
\begin{equation}
 F(u,v)=\min\left\{
 L(u,1-\pi(u))+b(v),\,
 a(u)+K(v,1-\pi(v))\right\}.
 \label{ir:compose-one}
\end{equation}
The two alternatives put the sole odd component on the left or on the
right. No assertion about several odd components is needed here.

The key point is that the other cuts of the tree remain admissible after
this projection. Consider two nested cuts
$X\mid(Y\cup Z)$ and $(X\cup Y)\mid Z$. Write their assignments as $x,y,z$
and put $i=\pi(x)$, $j=\pi(y)$. Their preferred decompositions have the form
\[
 F(x,y,z)=a(x)+B(y,z)=A_0(x,y)+b(z)
 \qquad\bigl((x,y,z)\in E_n\bigr).
\]
Here the notation $(x,y,z)\in E_n$ means that the combined assignment is
even. Holding $x,y$ fixed shows that $B(y,z)-b(z)$ is constant over the
permitted parity of $z$. Comparing $x$ of the same parity shows that this
constant depends only on $i,y$. Thus, for some functions $d_i$,
\begin{align}
 A_0(x,y)&=a(x)+d_i(y),\notag\\
 B(y,z)&=d_i(y)+b(z)
 \quad\hbox{when }\pi(z)=i\xor j.
 \label{ir:nested-bank}
\end{align}
The first cut's odd test gives functions $r,c$ with
\[
 F(x,y,z)=a(x)+B(y,z)+\min\{r(x),c(y,z)\}
 \qquad\bigl((x,y,z)\in O_n\bigr).
\]
Project $Z$ to its connector $q$ by \eqref{ir:project-components}.
The preferred values of the remaining component are $a(x)+d_i(y)$,
with $q=i\xor j$. On an odd row of that component,
$q=1\xor i\xor j$, so \eqref{ir:nested-bank}, with the other parity of
$x$, instead gives $B(y,z)-b(z)=d_{1-i}(y)$. The elementary identity
$\max_t\min(z,w_t)=\min(z,\max_t w_t)$ now yields
\begin{equation}
 L(x,y,q)=a(x)+d_{1-i}(y)+
 \min\left\{r(x),\max_{\pi(z)=q}c(y,z)\right\}
 \quad(q=1\xor i\xor j).
 \label{ir:inherit-odd}
\end{equation}
For the induced cut $X\mid(Y\cup\{q\})$, the preferred bank on its second
side is $d_{\pi(y)\xor q}(y)$. On the odd rows in
\eqref{ir:inherit-odd} this is precisely $d_{1-i}(y)$. Subtracting that
same bank leaves a minimum of a function of $x$ and a function of $(y,q)$.
Both induced tests therefore pass. Reversing the roles of the components
proves inheritance on the other side. Keeping the parity-dependent
$d_{1-i}$ is essential: nonflat preferred banks do not in general permit
all cuts to use one arbitrarily fixed gauge.

For sufficiency, cut an internal edge and repeat
\eqref{ir:project-components} inside both components. The remaining edge
cuts are nested with this cut, so the inheritance calculation applies at
every stage. The process ends at ternary tables. Repeated use of
\eqref{ir:compose-one} says that their preferred energies add to $F$ and
their one-violation energies have minimum $F$. More explicitly, composing
three or more components gives the minimum of all choices of the sole odd
component, regardless of the order of composition.

Move the preferred entries to the recovery bank of
Section~\ref{sec:preferred-recovery}. Lemma~\ref{lem:unary-freedom} says that
this change consists of connector unary transfers. Extend those same
transfers to the odd entries; they cancel on every complete assignment by
\eqref{eq:transfer-cancellation}, preserving each branch energy. If the
resulting odd entries are $t_v$, their one-violation branches satisfy
\[
 \min_v\{t_v(r_v^v(x))+C_v(x)\}=F(x),
 \qquad C_v(x)=\sum_{w\ne v}f_w(r_w^v(x)).
\]
Every branch is at least $F$. The least odd entry with this property is
\[
 t_v^{\rm can}(r)=
 \max_{\substack{x\in O_n\\r_v^v(x)=r}}
             \bigl(F(x)-C_v(x)\bigr),
\]
which is exactly \eqref{eq:canonical-odd}. Thus
$t_v^{\rm can}\le t_v$. Lowering every odd entry to this canonical maximum
keeps every branch at least $F$, while their minimum cannot increase from
$F$. Their minimum remains $F$, proving canonical gluing. All these
identities allow signed entries. For $n=3$ there is only one ternary block,
and the conclusion is immediate.

For necessity, cut an internal edge of a tree that passes preferred
recovery and canonical gluing. The preferred costs on its two components
give \eqref{ir:preferred-cut}. Group the one-violation branches by the side
containing the odd block. If it lies on the left, the right component is
entirely preferred and fixes its connector to $\pi(v)=1-\pi(u)$ on a
globally odd row. Thus its contribution is $b(v)$ and the left contribution
depends on $u$ alone. Every left-side branch is therefore a function of $u$
plus $b(v)$; symmetrically, every right-side branch is $a(u)$ plus a
function of $v$.
After subtracting $a+b$, minimization gives $H=\min(r,c)$.
Equation~\eqref{ir:min-matrix} proves the odd test.
\end{proof}

\subsection{A vertex budget from four preferred values}
\label{ir:vertex-cost}

Removing a block vertex partitions the observed leaves into three nonempty
sets. Its budget can be read from that partition, before choosing any
refinement inside the three sets. Let
$\mathcal P=(B_1,B_2,B_3)$ be any such tripartition of $U$, and choose one
representative coordinate $a_i\in B_i$ for $i=1,2,3$. For $x\in O_n$ put
\begin{equation}
 Q_{\mathcal P}(x)=\frac12\left[
 \sum_{i=1}^3 F(x\xor e_{a_i})-
 F(x\xor e_{a_1}\xor e_{a_2}\xor e_{a_3})\right].
 \label{ir:four-point}
\end{equation}
All four entries on the right are preferred. For each $r\in O_3$ define
\begin{align}
 j_{\mathcal P}(r)&=
 \max_{\substack{x\in O_n\\
  (\pi(x_{B_1}),\pi(x_{B_2}),\pi(x_{B_3}))=r}}
       \bigl(F(x)-Q_{\mathcal P}(x)\bigr),\notag\\
 \ell(\mathcal P)&=\frac12
   \left(\hbox{sum of the three largest values of }j_{\mathcal P}\right).
 \label{ir:intrinsic-budget}
\end{align}
For arbitrary partitions these are simply defined numbers. Their physical
meaning is needed only for vertices of a complete admissible tree.

\begin{lemma}[Intrinsic vertex budget]\label{ir:vertex-lemma}
If $\mathcal P$ occurs at a vertex $v$ of a tree passing preferred recovery,
then $Q_{\mathcal P}$ is the full affine background of the branch whose
sole violation is $v$. Consequently $j_{\mathcal P}$ and
$\ell(\mathcal P)$ are its canonical residuals and its budget
\eqref{eq:local-budget}. They are independent of the representatives and
of the refinements within $B_1,B_2,B_3$.
\end{lemma}
\begin{proof}
Fix $x\in O_n$ and its connector assignment with sole violation $v$.
Flipping $a_i$ makes the boundary row even. The new all-even connector
assignment differs along exactly the path from that leaf to $v$, by
\eqref{eq:cut-parity}. Flipping all three representatives changes the union
of those three paths.

At a block $w\ne v$, at most one of the paths passes through $w$. If none
does, its same preferred contribution occurs three times positively and
once negatively in \eqref{ir:four-point}. If one does, its changed preferred
row occurs once positively and once negatively, and cancels; the other two
rows give its unchanged preferred contribution. After division by two,
either case leaves exactly the original contribution at $w$.

At $v$, whose odd row is $r$, the remaining expression is
\[
 \frac12\left[f_v(r\xor e_1)+f_v(r\xor e_2)+f_v(r\xor e_3)
                         -f_v(r\xor111)\right].
\]
This is the affine extension \eqref{eq:affine-preferred} evaluated at $r$:
the formula holds for a constant and for each of the three coordinate
signs, hence for their linear combination. Thus
$Q_{\mathcal P}(x)$ is that affine value plus all other blocks' preferred
values. Maximizing $F-Q_{\mathcal P}$ over the contexts of $r$ is exactly
the canonical maximum \eqref{eq:canonical-odd} minus its affine extension.
This proves the residual and budget assertions. The calculation used only
the three parts of $\mathcal P$, proving the stated independence.
\end{proof}

\begin{example}[A nonflat intrinsic calculation]\label{ir:nonflat-example}
For four observed leaves set
\[
 F(x)=
 \begin{cases}
 40+\pi(x_1,x_2),&x\in E_4,\\
 45,&x\in O_4.
 \end{cases}
\]
The strict gap is $45-41=4$. Use the split
$\{1,2\}\mid\{3,4\}$. Preferred local banks may be chosen as $20+q$ on
the left and $20$ on the right, where $q$ is their connector. For an odd
boundary row write $a=\pi(x_1,x_2)$. The affine backgrounds of the left and
right one-violation branches are respectively $40+(1-a)$ and $40+a$.
Both blocks therefore have residual multiset $\{5,5,4,4\}$ and budget $7$.
The preferred mean is $A=81/2$, more than the total budget $14$.

For instance, at $x=0001$ choose representatives $1,2,3$ for the three
parts at the left vertex. The four preferred values in
\eqref{ir:four-point} are $41,41,40,40$, giving $Q_{\mathcal P}(x)=41$.
For the edge test choose $a(u)=40+\pi(u)$ and $b(v)=0$. The opposite-parity
residual is $H(u,v)=5-\pi(u)$, constant within each sector, and passes
\eqref{ir:odd-cut}. The example shows why a nonconstant preferred bank and
its parity-dependent changes must be retained in the proof.
\end{example}

\subsection{Assembling the best compatible tree}
\label{ir:recurrence-section}

Fix leaf $1$ as a root and put $V=U\setminus\{1\}$. A rooted component is
specified by its observed leaf set $S\subseteq V$. Assign a label
$\mathcal B(S)$ to every nonempty $S$. For a singleton set put
$\mathcal B(S)=0$. If the cut $S\mid S^c$ is not admissible, put
$\mathcal B(S)=+\infty$. In every other case with $|S|\ge2$, put
\begin{equation}
 \mathcal B(S)=
 \min_{\substack{B\mathbin{\dot\cup}C=S\\B,C\ne\varnothing}}
 \left[\mathcal B(B)+\mathcal B(C)+\ell(B,C,U\setminus S)\right].
 \label{ir:recurrence}
\end{equation}
Only one order of each bipartition is used, for example the order placing
the least labelled leaf of $S$ in $B$. The third part $U\setminus S$ is
nonempty because it contains the root leaf.

The label is a combinatorial minimum: partial components are not asserted
to be physical nonnegative networks. A finite label sums the intrinsic
vertex costs of a rooted binary component whose cuts are admissible. This
distinction avoids imposing extra local hypotheses on incomplete states.

\begin{proposition}[Exact recurrence]\label{ir:dp-exact}
The value $\mathcal B(V)$ is the minimum capacity sum over all complete
labelled trees passing preferred recovery and canonical one-violation
gluing. The minimum of an empty class is $+\infty$. Hence realization at
the minimum scope budget is possible exactly when
\begin{equation}
 \mathcal B(V)<+\infty\quad\hbox{and}\quad \mathcal B(V)\le A.
 \label{ir:root-test}
\end{equation}
\end{proposition}
\begin{proof}
Rooting a trivalent tree at observed leaf $1$ turns every block into a
binary branching. Its leaf cluster $S$ splits uniquely into the two
nonempty child clusters $B,C$. The associated vertex partition is
$(B,C,U\setminus S)$. Conversely, any complete sequence of choices in
\eqref{ir:recurrence} ending at singletons constructs a trivalent labelled
tree. Induction on $|S|$ therefore proves that the recurrence minimizes
the sum of intrinsic costs over exactly these rooted components. It does
not assume that arbitrary admissible cuts are compatible: the nesting of
the child subsets enforces compatibility.

For the full state $V$, Lemma~\ref{ir:compatible-cuts} identifies these
trees with the trees passing both canonical tests. Lemma~\ref{ir:vertex-lemma}
identifies every intrinsic vertex cost with its true local budget.
Theorem~\ref{thm:positive-reallocation} then makes \eqref{ir:root-test}
necessary and sufficient on an attaining tree. P1 gives the minimum-scope
interpretation among all width-two presentations.
\end{proof}

Store one minimizing bipartition at each finite nonsingleton state.
Following these choices back from $V$ recovers an attaining tree, to which
Proposition~\ref{prop:scalar-algorithm} applies without modification. Exact
equality in \eqref{ir:root-test} is accepted. A deterministic choice among
tied minima returns one witness; it does not assert uniqueness or classify
all attaining trees. At $n=3$ the root state has two leaves and its sole
branching is the single ternary block. There are no nontrivial internal
cuts, and the procedure is exactly the ternary capacity test.

\subsection{Exact arithmetic and independently checkable rejection}
\label{ir:complexity}
\label{ir:certificates}

The recurrence can use integers throughout. Let $f=DF$ be integral. For a
tripartition $\mathcal P$ and each of its four odd parity triples, maximize
\begin{equation}
 k_{\mathcal P}(x)=2f(x)-\sum_{i=1}^3 f(x\xor e_{a_i})
                +f(x\xor e_{a_1}\xor e_{a_2}\xor e_{a_3}).
 \label{ir:scaled-residual}
\end{equation}
These four maxima equal $2D j_{\mathcal P}(r)$. The sum of their three
largest values is consequently $4D\ell(\mathcal P)$. Store the recurrence
labels in these $1/(4D)$ units. If $b(V)$ is the resulting root integer,
the final finite comparison is
\begin{equation}
 2^{n-1}b(V)\le4\sum_{x\in E_n}f(x).
 \label{ir:integer-root}
\end{equation}
This accounts for the minus sign in the four-point formula and for the
quarter-grid scale, including at ties or negative residuals. This scale is
only an exact integer normalization of the budget recurrence and its
certificate; it is not an enlargement of the primitive output grid.
Proposition~\ref{prop:uniform-grid} restores the input grid after the
recurrence has selected a passing tree.

There are $2^{n-1}-1$ nonempty subset states. A cut test costs $O(N)$
arithmetic operations. The number of unordered nonempty bipartitions over
all states is
\[
 \frac{3^{n-1}-2^n+1}{2}.
\]
Each evaluated vertex cost scans $O(N)$ rows. Input, labels, admissibility
flags and minimizing choices occupy $O(N)$ words; the temporary row and
column data of one cut do too. There is no need to retain all
tripartitions or any list of complete trees. This proves the operation
and storage bounds in Theorem~\ref{ir:recognition}.

For bit size, let $s$ be the total explicit input bit length and choose
$D$ as the least common multiple of the input denominators. Then
$\log D\le s$ and the scaled input integers have $O(s)$ bits. If
$H=\max f$, every value in \eqref{ir:scaled-residual} has absolute value
at most $3H$, every scaled vertex cost has absolute value at most $9H$,
and a component has at most $n-2$ vertices. Every finite label therefore
has $O(s+\log n)$ bits. Integer arithmetic, parity computations and
subset bookkeeping give a polynomial bit bound in the explicit input
size. The $O(N)$ storage claim counts arithmetic words, not bits. This
algorithm remains exponential in $n$, and makes no claim for a succinct
representation or an oracle for $F$.

For construction, the supplied-tree recovery, canonical maxima and
positive reallocation use finite scans and exact arithmetic. Input-grid
rounding then uses one postorder parity pass and one nearest-point choice
per connector. The shifts and parity labels have $O(s+\log n)$ bits: the
canonical affine coefficients are on the quarter grid, and the subtree
sums add at most $n-2$ such terms. These steps introduce no search over
coefficients or denominators. Each local
P2 flow problem has a fixed-size graph; a shortest-augmenting-path flow
algorithm has a capacity-independent bound on that graph. It does not
iterate through the numerical capacities or the denominator. The output
has $O(n)$ cells and graph records, on the proved grid and within $[0,M]$.
Even the coarse independent evaluation obtained by enumerating at most
$5n-9$ variables in one elimination step has $O(N^5)$ states per step.
Thus exact construction and independent evaluation have polynomial bounds
in the explicit input size, although no comparable practical speed claim
is intended by that coarse bound.

A rejection certificate stores the exact problem identification, the
preferred-parity complementation, the scale $4D$ and the scaled labels
$b(S)$, with a separate symbol for infinity. An independent verifier,
given the expected target, recomputes the cut tests and vertex costs. In
increasing subset size it checks every singleton, excluded cut and Bellman
minimum in \eqref{ir:recurrence}. It then requires either an infinite root
label or failure of \eqref{ir:integer-root}. These finite checks prove the
recurrence's answer for that target; Proposition~\ref{ir:dp-exact} supplies
its all-tree meaning. A target digest identifies the record but does not
replace recomputing the mathematical predicates or binding them to the
expected input.

For example, set every preferred entry of a four-variable table to $6$
and every odd entry to $8$. Both block budgets are $3$, so equality at
the available mean $6$ is accepted. Now lower just the odd entry $0001$
to $7$. For every internal split, its opposite-parity matrix has that
entry below both its row and column maximum. All three possible internal
cuts fail \eqref{ir:odd-cut}, and the root label is infinite. This is an
all-tree rejection even though the intrinsic numerical budgets alone
would fit the preferred mean. A different failure is a finite root budget
strictly above that mean: every admissible topology then exceeds capacity.

The certificate verifies a finite recurrence, not P1, P2 or the universal
cut theorem itself. A record for a different target, an interrupted search,
or a resource-blocked construction proves no rejection. Inputs outside
the nonnegative strict-gap domain are outside this recognition theorem,
rather than negative instances of it. Together with the positive witness
construction, these arguments complete the proof of
Theorem~\ref{ir:recognition}.

%% file: assurance.tex
\section{Scope, further extensions, and assurance}
\label{sec:assurance}

\subsection{Scope and further directions}
The criterion applies to explicit rational nonnegative tables with a strict
global parity gap, at ordinary treewidth two and the minimum pair-scope
budget. The supplied-tree criterion and the intrinsic all-tree recognizer
are equivalent routes into the same exact constructor. The scalar budget
decides whether some allocation succeeds; it does not make every selected
allocation successful. A passing individual cut is likewise not sufficient:
its compatible tree and total budget must pass.

The all-tree algorithm is polynomial in the explicit table's length and bit
size, while remaining exponential in the number of boundary variables. It
does not address oracle or succinct inputs. For a rational target, the
constructor preserves any additive input grid $D^{-1}\mathbb Z$; its
nonnegative local tables can have zero even entries. This does not claim
a discrete grid for arbitrary real targets. Further questions include
practical improvements to the subset search and a description of all
minimizing topologies and allocations, rather than the one witness returned
by the constructor. None of these extensions is needed for recognition.

\subsection{Research standard, status and verification}
Preparation and assurance reporting follow AIM-R v2.6 Accepted~\cite{AIMR}.
The results are proof-supported conditional candidates under the imported
equality-graph and ternary synthesis premises P1 and P2; they have not met
AIM-R's established-status threshold. The general allocation implication is
proved by parity averaging and capacity inequalities. The all-tree argument
uses compatible-cut inheritance, four-point path cancellation and an exact
subset recurrence. Input-grid preservation uses a tree incidence-parity
equation followed by bounded connector rounding. These written arguments
supply the arbitrary-size claims; finite tests alone do not.

Prior scoped AI reviews cover the earlier allocation results. The intrinsic
recognition theorem and its global rejection interpretation have received a
scoped AI proof and software review. Its input-format finding
has been corrected; its conditional premises and candidate status remain.
The input-grid theorem and its supplied-tree rounding constructor have also
received a focused AI mathematical and software review. That review does not
cover the later all-tree executable; its integration has separate exact
implementation checks. Exact software
comparisons test decisions, minimum budgets, literal networks and corrupted
certificates. The independently written
negative verifier recomputes the finite recurrence; it does not verify the
universal imported premises. The accompanying Public Research Assurance
Record maps the statements, dependencies and edition-specific coverage.
No proof-assistant formalization is claimed.

\subsection{AI assistance and actual human assessment}
OpenAI Codex/GPT systems contributed substantive proof development, software,
tests, literature assessment and exposition. Anthropic Claude supplied
additional review of an earlier paper edition. Robert Barritz directed the
project, commissioned checks and retains release and correction responsibility.
No human mathematician examined this work. The author's reading is
non-specialist. The support distinguishes contextual mathematical reviews,
exact checks and the edition-specific fresh exposition assessment. An AI
assessment is prospective evidence about specialist understandability, not
evidence that a human specialist understood or verified the mathematics.

\subsection{Tools and computational resources}
\emph{Tool and Computational Resource Disclosure.} The implementation uses
Python exact rational and integer arithmetic for recovery, recognition,
construction and literal evaluation. Recognition uses intrinsic cut matrices
and dynamic programming; local synthesis uses exact fixed-size flows.
The public reproduction routes need no numerical solver, accelerator,
network access or external AI service. Small reference tests enumerate trees
only to compare with the earlier supplied-tree method; the production
recognizer does not. Detailed software versions, measured local costs and
checked scopes are in the Verification and Reproducibility Report.
AI-service inference costs were not measured.

\subsection{Reproducibility and supporting material}
The accompanying \texttt{RT\_NONFLAT\_SUN\_TREES\_20261024\_V10\_SUPPORT.zip}
contains the identical article PDF, complete sources, exact implementation,
premise sources and claim-to-evidence records. Start with \texttt{README.md}
and the subordinate \emph{Verification and Reproducibility Report}, edition 10.
Quick and full routes distinguish illustrative checks, exact finite
comparisons and identity checks. Separate command-line entry points perform
all-tree recognition and independent rejection checking; the latter can
bind a supplied certificate to an independently specified target.

This edition is identified by
\url{https://doi.org/10.5281/zenodo.23620355}.
Published edition 8 is identified by
\url{https://doi.org/10.5281/zenodo.23605075}; it contains the intrinsic
all-tree theorem but not this edition's input-grid preservation argument. The series record is
\url{https://doi.org/10.5281/zenodo.23579507}. Exact identities of the present
article and support are recorded in the accompanying edition record.

\subsection{Reuse and declarations}
Original text, software and data are offered under CC0 1.0. Imported material
retains its applicable rights and attribution. Applicable declarations are
recorded in the support; no journal-specific submission policy is invoked.

\subsection{Corrections}
Reports should identify the edition and affected statement and may be sent
through \url{https://tally.so/r/XxVr7O}. Released editions are preserved and
substantive corrections linked to the affected version. The AIM-R correction
process also applies to credible reports that a load-bearing argument cannot
be followed from the paper and its linked support.